\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{flafter,placeins,booktabs,needspace,array}
\usepackage[table,dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Fair and Efficient Allocations May Not Exist under Matroid Constraints},pdfauthor={Benjamin Cookson, Dominik Peters, Nisarg Shah}}
\usepackage{thm-restate}
\usepackage[nameinlink,capitalize]{cleveref}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{table}{Table}{Tables}
\crefname{equation}{Equation}{Equations}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\providecommand{\noopsort}[1]{}
\newcommand{\R}{\mathbb R}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cT}{\mathcal T}

\newcommand{\pos}[1]{[#1]_+}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\normalsize\normalfont\def\and{\end{tabular}\hspace{1.5em}\begin{tabular}[t]{c}}\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{Fair and Efficient Allocations May Not Exist\\under Matroid Constraints}
\author{Benjamin Cookson\\University of Toronto \and Dominik Peters\\CNRS, Universit\'e Paris Dauphine--PSL \and Nisarg Shah\\University of Toronto}
\begin{document}
\maketitle

\begin{abstract}
Envy-freeness up to one item (EF1) and Pareto optimality (PO) are compatible for additive goods and for additive chores. A major open question asks whether this remains true under matroid constraints. We answer it negatively: there exist matroid-constrained instances, both with goods and with chores, that admit a complete feasible allocation but no complete feasible allocation that is EF1 and PO.

We then study special classes of matroids. For chores, the impossibility holds even under partition matroids. In contrast, if the items form categories of identical items, with an arbitrary matroid on each category, then allocations that are EF1 and even fractionally Pareto optimal exist, both for goods and for chores. This covers goods with copies and course allocation, also under bounds on bundle sizes. For two agents, EF1 and PO allocations exist under all base-orderable, graphic, and regular matroids, among others.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by various OpenAI models leading up to \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
In many fair division problems, an agent may receive only certain sets of items. A student takes at most one seat in each course and a bounded number of courses, and a referee reviews a limited number of papers from each area. Matroids capture such constraints. As in most of the literature on constrained fair division, we require every bundle to be independent in the same matroid.

For additive valuations without constraints, envy-freeness up to one item (EF1)~\citep{LiptonMarkakisMosselSaberi2004,Budish2011} is compatible with Pareto optimality (PO), both for goods and for chores. For goods, maximizing Nash welfare, with the usual convention when the maximum is zero, yields both~\citep{CaragiannisEtAl2019}. Both goods~\citep{BarmanKrishnamurthyVaish2018} and chores~\citep{Mahara2026Chores} even admit EF1 allocations that are fractionally Pareto optimal (fPO), so that no fractional reallocation is a Pareto improvement.

Under matroid constraints, maximizing Nash welfare no longer suffices: even if goods may remain unallocated, it yields PO together with only a $1/2$-approximation of EF1~\citep{CooksonEbadianShah2025,WangChenNong2026}. \citet{CooksonEbadianShah2025} describe the existence of EF1 and PO allocations under matroid constraints as a major open question.
\begin{center}
\emph{Does every matroid constraint that admits a complete feasible allocation\\also admit a complete feasible allocation that is EF1 and PO?}
\end{center}

\subsection{Our Results}\label{sec:results}
We answer this question negatively, both for goods and for chores.

\begin{restatable}{theorem}{thmMain}\label{thm:main}
There exist matroid-constrained instances with additive goods and with additive chores that admit a complete feasible allocation but no complete feasible allocation that is EF1 and PO.
\end{restatable}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{5pt}
\setlength{\aboverulesep}{0pt}\setlength{\belowrulesep}{0pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{\hspace{4pt}}lccccccl@{\hspace{4pt}}}
\toprule
& \multicolumn{3}{c}{EF1 and PO} & \multicolumn{3}{c}{EF1 and fPO} & \\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Matroid constraint & Goods & Chores & Mixed & Goods & Chores & Mixed & Result\\
\midrule
\rowcolor{MidnightBlue!12}\textbf{All matroids} & \textbf{NO} & \textbf{NO} & \textbf{NO} & \textbf{NO} & \textbf{NO} & \textbf{NO} & \textbf{Thm.~\ref{thm:main}}\\
\midrule
\multicolumn{8}{@{\hspace{4pt}}l}{\emph{Special matroid classes (\cref{sec:classes})}}\\
Partition & ? & No & No & No & No & No & Thms.~\ref{thm:partition-chores},~\ref{thm:fpo}\\
Categories of identical items & Yes & Yes & Yes & Yes & Yes & Yes & Thm.~\ref{thm:categories}\\
\midrule
\multicolumn{8}{@{\hspace{4pt}}l}{\emph{Two agents (\cref{sec:two})}}\\
Block exchange & Yes & Yes & Yes & No & No & No & Thm.~\ref{thm:two-po}, Prop.~\ref{prop:fpo-two}\\
Laminar & Yes & Yes & Yes & Yes & Yes & Yes & Thm.~\ref{thm:two-fpo}\\
\bottomrule
\end{tabular}
\caption{Does every instance in the class that admits a complete feasible allocation admit one that is fair and efficient? For mixed manna, EF1 is replaced by EF[1,1]. The answer for goods under partition matroids is open.}\label{tab:results}
\end{table}

Thus matroid constraints break the compatibility of fairness and efficiency that holds for goods and for chores without constraints. Fairness alone is not the obstacle. Our instances admit complete feasible EF1 allocations, but every such allocation is Pareto dominated by another complete feasible allocation.

The impossibility does not rely on complicated matroids or on many agents. In all our instances for \cref{thm:main}, the matroid is graphic, so the items are the edges of a graph and every bundle must be a forest, and such instances exist for every number of agents $n\ge3$. For three agents, $42$ goods or $9$ chores suffice.

For goods, weakening EF1 to allow more deletions does not help either. For every $k\ge1$, there are instances that even admit a complete feasible envy-free allocation, but in which no complete feasible PO allocation is envy-free up to $k$ items (\cref{prop:efk}). \Cref{thm:main} also carries over to \emph{mixed manna}, in which an item may be a good for some agents and a chore for others. A natural fairness notion there is EF[1,1], under which envy must disappear after deleting at most one item from each of the two bundles. It coincides with EF1 for goods and for chores, so it is incompatible with PO under matroid constraints as well.

\paragraph{Special matroid classes.} \Cref{thm:main} rules out a guarantee for all matroids, so we ask which additional structure restores compatibility. \Cref{tab:results} summarizes the answers. For chores, it does not suffice that the matroid is a partition matroid, which partitions the items into categories and bounds the number of items that an agent receives from each category.

\begin{restatable}{theorem}{thmPartition}\label{thm:partition-chores}
There exist instances with additive chores under a partition matroid that admit a complete feasible allocation but no complete feasible allocation that is EF1 and PO.
\end{restatable}

For goods under partition matroids, we are unable to rule out the existence of EF1 and PO allocations. However, the stronger combination of EF1 and fPO, which \citet{CooksonShahVerma2026} ask about, remains impossible, for goods as well as for chores.

\begin{restatable}{theorem}{thmFpo}\label{thm:fpo}
There exist instances with additive goods and with additive chores under a partition matroid that admit a complete feasible allocation but no complete feasible allocation that is EF1 and fPO.
\end{restatable}

Both negative results use categories that contain items of different values. Our main positive result shows that compatibility is restored when every category consists of identical items, even if the matroid within each category is arbitrary. We say that an instance has \emph{categories of identical items} if the items are partitioned into categories, every agent values all items of a category equally, and the matroid is a direct sum of matroids on the categories. The guarantee also holds under size bounds: for integers $L\le H$, an allocation is \emph{$(L,H)$-balanced} if every agent receives at least $L$ and at most $H$ items.

\begin{restatable}{theorem}{thmCategories}\label{thm:categories}
If an instance with categories of identical items admits a complete feasible $(L,H)$-balanced allocation, then it admits one that is EF[1,1] and fPO among complete feasible $(L,H)$-balanced fractional allocations. The same holds with ``partial'' in place of ``complete.''
\end{restatable}

For goods with copies, this answers a question of \citet{CooksonEbadianShah2025} affirmatively, even with fPO in place of PO and under size bounds (\cref{cor:copies}). For course allocation with seat capacities and bounds on course loads, it gives EF1 and fPO allocations that may leave seats vacant, answering a question of \citet{Shah2024CourseQuestion} (\cref{cor:courses}). It also recovers the existence of EF[1,1] and fPO allocations when only the bundle sizes are bounded~\citep{CooksonShahVerma2026,CooksonShahVerma2026Addendum}, which includes uniform matroids (\cref{cor:uniform}). Computing the allocations of \cref{thm:categories} is PPAD-complete, but possible in polynomial time for every fixed number of agents (\cref{prop:computation}).

For goods with copies without size bounds, \citet{Shah2026Chores} independently proves that EF1 and fPO allocations exist for rational values, as a consequence of membership in PPAD. The two proofs are very different: his builds on the argument of \citet{Mahara2026Chores} for chores, whereas ours builds on that of \citet{CooksonShahVerma2026} for balanced allocations. Beyond this common case, he proves that the problem is PPAD-hard already for goods with copies and gives approximation algorithms, while \cref{thm:categories} allows arbitrary matroids on the categories, values of both signs, size bounds, and partial allocations.

\paragraph{Two agents.} For two agents, we introduce a block-exchange property of matroids (\cref{def:block}), which requires that the two bundles of any complete feasible allocation can be exchanged through several sequences of small steps, each starting from this allocation. The property holds for base-orderable, graphic, split, regular, and max-flow min-cut matroids. It is implied by Gabow's serial symmetric exchange conjecture, and we conjecture that every matroid has it.

\begin{restatable}{theorem}{thmTwoPo}\label{thm:two-po}
If an instance with two agents under a matroid with the block-exchange property admits a complete feasible $(L,H)$-balanced allocation, then it admits one that is EF[1,1] and PO among complete feasible $(L,H)$-balanced allocations.
\end{restatable}

\begin{restatable}{theorem}{thmTwoFpo}\label{thm:two-fpo}
If an instance with two agents under a laminar matroid admits a complete feasible $(L,H)$-balanced allocation, then it admits one that is EF[1,1] and fPO among complete feasible $(L,H)$-balanced fractional allocations.
\end{restatable}

Laminar matroids generalize partition matroids and have the block-exchange property. In \cref{thm:two-po}, PO cannot be strengthened to fPO, even for transversal matroids (\cref{prop:fpo-two}).

\subsection{Techniques}

\paragraph{Impossibility for goods.} We use a cycle whose vertices are joined to a hub by parallel spokes. The numbers of edges force every bundle in a complete feasible allocation to be a spanning tree. Orienting all trees away from the hub forces the entire cycle to point in one direction. Reversing this direction interchanges the losses that two of the agents incur from receiving a cycle edge in place of a spoke. The bounds imposed by EF1 then let us redistribute the cycle edges after the reversal to obtain a Pareto improvement. Hence no EF1 allocation is PO.

\paragraph{Impossibility for chores.} We use the complete graph on four vertices with the three edges at one vertex doubled. Every complete feasible allocation again consists of spanning trees, which leaves few attainable cost vectors. In every PO allocation, one of two designated agents holds a tree with edge costs $1,3,3$ and envies the other, whose tree costs $3$ in total, even after deleting her costliest edge.

\paragraph{Impossibility for chores under partition matroids.} We use four agents and two categories of four chores each. PO forces each of two pairs of agents to receive its two cheapest chores. EF1 forces the members of each pair to split these chores. The pairs disagree on how to divide the four remaining chores, so someone must take a costly chore. Giving that agent two moderately costly chores and her partner both cheap ones lets us improve both agents without hurting the other pair.

\paragraph{Categories of identical items.} We replace each category by types of identical copies with per-agent caps, using the matroid union theorem to show that this replacement preserves exactly the attainable numbers of items that each agent receives from each category. A zero-valued dummy type with per-agent cap $H-L$ then turns the bounds $L\le|X_i|\le H$ into equal bundle sizes. For the resulting instance, we adapt the welfare-dual, price-interlacing, and KKM argument of \citet{CooksonShahVerma2026}; \citet{IgarashiMeunier2026} used the KKM lemma on the simplex of welfare weights earlier, for allocation under category constraints, and \citet{BarmanEtAl2025} did so independently for mixed manna without constraints. The new ingredient is a comparison of prices that handles per-agent caps together with values of both signs.

\paragraph{Two agents.} For PO, the first agent proposes a partition attaining her maximin share among feasible partitions, the second agent chooses a bundle, and we take a Pareto improvement. Under the block-exchange property, if the first agent's envy exceeded the EF[1,1] allowance, she could follow an exchange sequence until her bundle first gains value. Each step changes this value by at most the allowance, so both bundles of the resulting partition would be worth more to her than her current bundle, contradicting the definition of the maximin share. For fPO under laminar matroids, the feasible bundles of the first agent form the bases of an auxiliary matroid, the maximizers of positively weighted welfare are connected by single exchanges, and a crossing argument as in the generalized Adjusted Winner algorithm~\citep{AzizEtAl2022Mixed,ShoshanHazonSegalHalevi2023} finds an EF[1,1] allocation among them.

\subsection{Related Work}

\paragraph{Fairness and efficiency under constraints.} \citet{CooksonEbadianShah2025} prove that allocations maximizing Nash welfare, which may leave items unallocated, are $1/2$-EF1 and PO under every matroid, as do \citet{WangChenNong2026} independently. \citet{CooksonEbadianShah2025} also show that the same holds for allocations maximizing Nash welfare among complete feasible allocations under base-orderable matroids. For two agents under category capacities, \citet{ShoshanHazonSegalHalevi2023} give a polynomial-time algorithm that returns an EF[1,1] allocation maximizing welfare for strictly positive weights, which is therefore fPO by \cref{lem:poly}, and ask whether their algorithm extends to more agents and to matroid constraints. \citet{IgarashiMeunier2026} find, under category capacities and for any number of agents, a PO allocation together with a bounded set of items whose reallocation makes any specified agent envy-free while preserving PO. \citet{CooksonShahVerma2026} prove that EF[1,1] and fPO allocations of mixed manna exist under balancedness, and \citet{CooksonShahVerma2026Addendum} extend this to arbitrary lower and upper bounds on bundle sizes that are the same for all agents. Beyond additive valuations, \citet{MackenzieSuzuki2026} and \citet{ChandramouleeswaranNimbhorkar2026} independently show that EF1 and PO can be incompatible for submodular valuations, and \citet{ChandramouleeswaranNimbhorkar2026} show that this persists for coverage valuations when any fixed number of deletions is allowed; the two-agent obstruction to fPO of \citet{MackenzieSuzuki2026} for weighted matroid-rank valuations uses matroids in the valuations rather than in the feasibility constraint.

\paragraph{Fairness under matroid constraints.} \citet{BiswasBarman2018} give a polynomial-time algorithm for a complete EF1 allocation of additive goods under a partition matroid whenever a complete feasible allocation exists, and prove the existence of EF1 allocations for identical valuations under laminar matroids. For two agents with additive goods, \citet{DrorFeldmanSegalHalevi2023} obtain EF1 under a base-orderable matroid and, under agent-specific category capacities, a variant of EF1 that compares the bundle of an agent with her best feasible subset of the other bundle. For a base-orderable matroid, they also obtain EF1 for any number of agents with identical valuations, and an EF1 allocation that maximizes utilitarian welfare for three agents with binary valuations. \citet{BercziLiuReisTarnawski2026} give a strongly polynomial algorithm that partitions a matroid into EF1 bases under identical nonnegative valuations. With zero-valued padding and cut-and-choose, this gives EF1 for two agents under every matroid that admits a complete feasible allocation. \citet{AkramiLiuRajVegh2026} show that, under Gabow's conjecture, every leximin partition into bases is EF1 for identical additive valuations of goods. \citet{CooksonShah2026Reductions} prove EF1 under laminar matroids for three agents and under transversal matroids for any number of agents, and \citet{Equbal2026} independently proves the laminar case. Apart from the welfare-maximizing allocation of \citet{DrorFeldmanSegalHalevi2023}, which is fPO by \cref{lem:poly}, these results concern fairness alone; for identical valuations, every complete allocation is fPO, since all complete fractional allocations have the same total utility.

\paragraph{Fairness and efficiency without constraints.} For goods, EF1 is compatible with PO~\citep{CaragiannisEtAl2019} and with fPO~\citep{BarmanKrishnamurthyVaish2018}. For chores, \citet{GargMurhekarQin2023,GargMurhekarQin2024} give algorithms for EF1 and fPO allocations with three agents, and \citet{Mahara2026Chores} proves that EF1 and fPO allocations exist for any number of agents. For mixed manna, \citet{AzizEtAl2022Mixed} give EF1 allocations for any number of agents and EF1 and PO allocations for two agents, \citet{GargSharma2024} obtain EF1 and fPO allocations for two agents, and \citet{MackenzieSuzuki2026} show that EF1 and fPO can be incompatible for three agents, while the compatibility of EF1 and PO remains open~\citep{AzizEtAl2022Mixed,BarmanVerma2026}. \citet{BarmanVerma2026} prove that introspective and extrospective relaxations of EF1 are each compatible with fPO, \citet{Shah2026Frontier} proves that both relaxations can be achieved simultaneously with fPO and that EF1 and PO allocations exist whenever some complete allocation gives every agent nonnegative utility, and \citet{CooksonShahVerma2026} prove that EF[1,1] is compatible with fPO.

\section{Model}\label{sec:model}
Let $N=[n]$ be a set of $n\ge1$ agents and $E$ a set of $m$ indivisible items. Agent $i$ has an additive valuation $v_i$ with item values $v_i(g)\in\R$, so $v_i(S)=\sum_{g\in S}v_i(g)$ for $S\subseteq E$. Item values may be positive, negative, or zero, independently for each agent and item; such instances are called \emph{mixed manna}. In an instance of \emph{goods}, all values are nonnegative, and in an instance of \emph{chores}, all values are nonpositive and we write $c_i=-v_i$ for the cost function of agent $i$.

\paragraph{Matroids.} A \emph{matroid} $M=(E,\cI)$ consists of a nonempty family $\cI$ of \emph{independent} subsets of $E$ that is closed under taking subsets and satisfies the augmentation property: if $I,J\in\cI$ and $|I|<|J|$, then $I\cup\{g\}\in\cI$ for some $g\in J\setminus I$. A \emph{basis} is a maximal independent set, and all bases have the same size, the \emph{rank} of $M$. We use standard notions such as the rank function $r_M$, restriction, contraction, minors, direct sums, and truncation~\citep{oxley2011matroid}, and write $A-a+b$ for $(A\setminus\{a\})\cup\{b\}$, and similarly $A+b$ and $A-a$. The \emph{independence polytope} $P(M)$ is the convex hull of the incidence vectors of the independent sets. In a \emph{uniform} matroid of rank $r$, the independent sets are the sets of size at most $r$; the uniform matroid of rank $|E|$ is the \emph{free} matroid. In a \emph{laminar} matroid, there is a laminar family $\cJ$ of subsets of $E$ with integer capacities $q_J$, and $X$ is independent if $|X\cap J|\le q_J$ for every $J\in\cJ$. A \emph{partition} matroid is the special case in which the members of $\cJ$, called \emph{categories}, are pairwise disjoint. In a \emph{transversal} matroid, each item has a set of allowed slots, and $X$ is independent if its items can be assigned to distinct allowed slots. In the \emph{graphic} matroid of a graph, $E$ is the edge set and the independent sets are the forests. A matroid is \emph{base-orderable} if, for any two bases $A$ and $B$, there is a bijection $\sigma\colon A\to B$ such that $A-a+\sigma(a)$ and $B-\sigma(a)+a$ are bases for every $a\in A$, and \emph{strongly base-orderable} if, moreover, $(A\setminus K)\cup\sigma(K)$ and $(B\setminus\sigma(K))\cup K$ are bases for every $K\subseteq A$~\citep{brualdiScrimger1968,brualdi1969,boninSavitsky2016}.

\paragraph{Allocations.} An \emph{allocation} $X=(X_1,\ldots,X_n)$ consists of pairwise disjoint bundles $X_i\subseteq E$. It is \emph{complete} if $\bigcup_iX_i=E$; we speak of \emph{partial} allocations when completeness is not required. It is \emph{feasible} if $X_i\in\cI$ for every agent $i$. For integers $L\le H$, it is \emph{$(L,H)$-balanced} if $L\le|X_i|\le H$ for every agent $i$, and it is \emph{balanced} if it is $(\lfloor m/n\rfloor,\lceil m/n\rceil)$-balanced. Every allocation is $(0,m)$-balanced. A \emph{fractional allocation} $x\in[0,1]^{N\times E}$ assigns a fraction $x_{ig}$ of item $g$ to agent $i$, who receives utility $v_i(x_i)=\sum_{g\in E}v_i(g)x_{ig}$, where $x_i$ is the row of agent $i$. It is \emph{complete} if $\sum_ix_{ig}=1$ for every item $g$, and a partial fractional allocation satisfies $\sum_ix_{ig}\le1$. It is \emph{feasible} if $x_i\in P(M)$ for every agent $i$, and \emph{$(L,H)$-balanced} if $L\le x_i(E)\le H$ for every agent $i$, where $x_i(E)=\sum_{g\in E}x_{ig}$. We identify an allocation with the fractional allocation formed by the incidence vectors of its bundles.

\paragraph{Fairness.} For an additive valuation $v$ and bundles $S$ and $T$, let
\[
D_v(S,T)=\max\bigl(\{0\}\cup\{v(g):g\in T\}\bigr)+\max\bigl(\{0\}\cup\{-v(g):g\in S\}\bigr),
\]
and write $D_i=D_{v_i}$. An allocation $X$ is \emph{envy-free up to one good and one chore}, or \emph{EF[1,1]}, if $v_i(X_j)-v_i(X_i)\le D_i(X_i,X_j)$ for all agents $i$ and $j$. Equivalently, the envy of agent $i$ toward agent $j$ disappears after deleting at most one item from $X_j$ and at most one item from $X_i$. This is the unrestricted variant of the notion of \citet{ShoshanHazonSegalHalevi2023}, who denote it by EF[1,1,U]; we follow \citet{IgarashiMeunier2026} and \citet{CooksonShahVerma2026} in writing EF[1,1]. For goods, $D_i(X_i,X_j)$ is the largest value to agent $i$ of an item in $X_j$, and EF[1,1] is \emph{envy-freeness up to one item}, or \emph{EF1}~\citep{LiptonMarkakisMosselSaberi2004,Budish2011}. For chores, $D_i(X_i,X_j)$ is the largest cost to agent $i$ of an item in $X_i$, and EF[1,1] is again EF1. For mixed manna, the relaxation of \citet{AzizEtAl2022Mixed}, which permits a single deletion from either bundle, can fail under constraints even with one category of capacity one that contains one good and one chore~\citep{ShoshanHazonSegalHalevi2023}.

\paragraph{Efficiency.} A fractional allocation $y$ \emph{Pareto dominates} a fractional allocation $x$ if $v_i(y_i)\ge v_i(x_i)$ for every agent $i$, with strict inequality for at least one agent. Given a set of allocations, an allocation is \emph{Pareto optimal}, or \emph{PO}, among them if none of them Pareto dominates it, and it is \emph{fractionally Pareto optimal}, or \emph{fPO}, among a set of fractional allocations if none of them Pareto dominates it. Unless stated otherwise, PO is among complete feasible allocations and fPO is among complete feasible fractional allocations. Being fPO among a set of fractional allocations implies being PO among its integral members.

\section{EF1 and PO Are Incompatible under Matroid Constraints}\label{sec:main}
In this section, we prove our main result.

\thmMain*

We give an instance for goods in \cref{sec:goods} and one for chores in \cref{sec:chores}. In both, the matroid is graphic and every bundle in a complete feasible allocation is a spanning tree. \Cref{fig:graphs} shows the two graphs for three agents.

\begin{figure}[t]
\centering
\begin{tikzpicture}[vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=11pt,font=\scriptsize},>=stealth]
\node[vertex] (h) at (0,0) {$0$};
\foreach \i in {1,...,14} \node[vertex] (v\i) at ({90-360/14*(\i-1)}:2.45) {$\i$};
\foreach \i in {1,...,14} {\draw[black!45] (h) to[bend left=5] (v\i); \draw[black!45] (h) to[bend right=5] (v\i);}
\foreach \t in {1,3,...,13} {\pgfmathtruncatemacro\s{\t+1}\draw[->,very thick,MidnightBlue] (v\s)--(v\t);}
\foreach \t in {2,4,...,14} {\pgfmathtruncatemacro\s{mod(\t,14)+1}\draw[->,very thick,densely dashed,BrickRed] (v\s)--(v\t);}
\node at (0,-3.15) {(a) Goods};
\begin{scope}[xshift=7.6cm,yshift=-.55cm]
\node[vertex] (u0) at (0,0) {$0$};
\node[vertex] (u1) at (90:2.9) {$1$};
\node[vertex] (u2) at (210:2.9) {$2$};
\node[vertex] (u3) at (330:2.9) {$3$};
\begin{scope}[every node/.style={font=\footnotesize,fill=white,inner sep=1pt}]
\draw (u0) to[bend left=30] node[pos=.36] {$a{:}\,3,6$} (u1);
\draw (u0) to[bend right=30] node[pos=.64] {$a'{:}\,1,1$} (u1);
\draw (u0) to[bend right=22] node[pos=.6] {$b{:}\,6,3$} (u2);
\draw (u0) to[bend left=22] node[pos=.6] {$b'{:}\,1,1$} (u2);
\draw (u0) to[bend left=22] node[pos=.6] {$c{:}\,1,1$} (u3);
\draw (u0) to[bend right=22] node[pos=.6] {$c'{:}\,1,1$} (u3);
\draw (u1) to[bend right=12] node {$d{:}\,6,6$} (u2);
\draw (u1) to[bend left=12] node {$e{:}\,6,3$} (u3);
\draw (u2) to[bend right=12] node {$f{:}\,3,6$} (u3);
\end{scope}
\node at (0,-2.6) {(b) Chores};
\end{scope}
\end{tikzpicture}
\caption{The graphs in the proof of \cref{thm:main} for $n=3$. In (a), every spoke is doubled, the edges of $A$ are solid, the edges of $B$ are dashed, and the arrows show one of the two possible directions of the rim. In (b), every edge is labeled with its costs to agents $1$ and $2$, and agent $3$ has cost $1$ for every edge.}\label{fig:graphs}
\end{figure}

\subsection{Goods}\label{sec:goods}
\begin{proposition}\label{prop:goods}
For every $n\ge3$, there is an instance with $n$ agents and additive goods under a graphic matroid that admits a complete feasible EF1 allocation but no complete feasible allocation that is EF1 and PO.
\end{proposition}
\begin{proof}
\emph{The instance.} Set $\ell=2n+1$. Take a cycle on vertices $1,\ldots,2\ell$ in cyclic order and join each vertex to a hub $0$ by $n-1$ parallel spokes. For $1\le t\le\ell$, put the edge $\{2t-1,2t\}$ in $A$ and the edge $\{2t,2t+1\}$ in $B$, with indices modulo $2\ell$. A spoke has the parity of its rim endpoint. The item values are
\[
\begin{array}{lcccc}\toprule
\text{Agent}&\text{Odd spoke}&\text{Even spoke}&A&B\\\midrule
1&5&11&1&1\\
2&11&5&1&1\\
i\ge3&11&11&1&11\\\bottomrule
\end{array}
\]

\emph{Complete feasible allocations.} There are $2\ell n$ edges, so each bundle in a complete feasible allocation is a spanning tree. Orient each tree away from the hub. Across the trees, each rim vertex has $n$ incoming edges, of which $n-1$ are spokes. Thus exactly one rim edge enters each vertex, forcing a consistent direction around the rim.

Conversely, choose either direction and assign the rim edges arbitrarily to at least two distinct owners. At each vertex, give one spoke to each agent except the owner of the incoming rim edge. In each bundle, following incoming edges backwards leads to the hub, since a directed cycle would require the whole rim. This gives a partition into spanning trees.

Write $x_j=|X_j\cap A|$ and $y_j=|X_j\cap B|$. When the edges of $A$ point to odd vertices, each replaces an odd spoke in its owner's bundle, and each edge of $B$ replaces an even spoke. Hence
\[
\begin{aligned}
v_1(X_j)&=16\ell-4x_j-10y_j, & v_2(X_j)&=16\ell-10x_j-4y_j,\\
v_i(X_j)&=22\ell-10x_j &&(i\ge3).
\end{aligned}
\]
Reversing the rim interchanges the first two formulas.

\emph{An EF1 allocation.} For a complete feasible EF1 allocation, give every agent two edges of $A$ and give agent $3$ the remaining edge of $A$ and all of $B$. Only agent $3$ envies anyone, by $10$, and every other bundle contains a spoke worth $11$ to her.

\emph{Consequences of EF1 and PO.} Suppose that a complete feasible allocation is EF1 and PO. Relabel agents $1,2$ if necessary so that the displayed formulas apply. Agent $3$ cannot hold all of $A$, since she would envy agent $1$ by $10\ell>11$. Thus we can transfer all edges of $B$ held by agents $1,2$ to agent $3$, keeping the direction and the owners of $A$ fixed and reassigning the spokes as above. If any such edge moves, at least two agents own rim edges, every donor gains, and agents $i\ge3$ are indifferent. Pareto optimality therefore gives $y_1=y_2=0$.

Write $a=x_1$ and $b=x_2$. Since no item is worth more than $11$, the EF1 comparisons of agent $1$ and of each $i\ge3$ with agent $2$ give $4(a-b)\le11$ and $10(x_i-b)\le11$, respectively. By integrality, $a\le b+2$ and $x_i\le b+1$ for $i\ge3$. It follows that
\[
 2n+1=\ell=a+b+\sum_{i=3}^n x_i\le nb+n,
\]
so $b\ge2$ and $a\le2b$.

\emph{A Pareto improvement.} Now reverse the rim, keeping all rim edges of agents $i\ge3$ with their owners. Give agents $1,2$ respectively $a'=\lfloor a/3\rfloor$ and $b'=b+\lceil 2a/3\rceil$ of their $a+b$ edges of $A$. This is feasible since $b'>0$ and all edges of $B$ belong to agents $i\ge3$. The losses of agents $1,2$ relative to $16\ell$ become
\[
 10a'\le 10a/3\le4a,\qquad
 4b'\le4\bigl(2b+\lceil b/3\rceil\bigr)\le10b,
\]
where $\lceil b/3\rceil\le b/2$ for every integer $b\ge2$. Agent $1$ gains strictly if $a>0$, and agent $2$ gains strictly if $a=0$. Every other agent is indifferent, contradicting PO.
\end{proof}

The instance has $2n(2n+1)$ goods with values in $\{1,5,11\}$. For $n=3$, these are $42$ goods. We next show that a longer rim rules out any fixed number of deletions. For an integer $k\ge1$, an allocation $X$ of goods is \emph{envy-free up to $k$ items}, or \emph{EF$k$}, if for all agents $i$ and $j$, there is a set $S\subseteq X_j$ with $|S|\le k$ and $v_i(X_i)\ge v_i(X_j\setminus S)$.

\begin{proposition}\label{prop:efk}
For all $n\ge3$ and $k\ge1$, there is an instance with $n$ agents and additive goods under a graphic matroid that admits a complete feasible envy-free allocation but no complete feasible allocation that is EF$k$ and PO.
\end{proposition}
\begin{proof}
Use the construction in the proof of \cref{prop:goods} with $\ell=5kn$. Giving every agent $5k$ edges of $A$ and giving agent $3$ all of $B$ yields a complete feasible envy-free allocation, by the displayed formulas for $v_i(X_j)$. Suppose that a complete feasible allocation is EF$k$ and PO. Agent $3$ cannot hold all of $A$, since she would envy agent $1$ by $10\ell>11k$. As before, PO gives $y_1=y_2=0$. With $a=x_1$ and $b=x_2$, EF$k$ gives $4(a-b)\le11k$ and $10(x_i-b)\le11k$ for $i\ge3$, so
\[
5kn=a+b+\sum_{i=3}^nx_i\le nb+\frac{11k}{4}+(n-2)\frac{11k}{10}.
\]
Hence $b\ge\frac{39k}{10}-\frac{11k}{20n}\ge3k$, and therefore $a\le b+\frac{11k}{4}\le2b$. Since $b\ge2$ and $a\le2b$, reversing the rim as in the proof of \cref{prop:goods} gives a Pareto improvement, a contradiction.
\end{proof}

\subsection{Chores}\label{sec:chores}
\begin{proposition}\label{prop:chores}
For every $n\ge3$, there is an instance with $n$ agents and additive chores under a graphic matroid that admits a complete feasible EF1 allocation but no complete feasible allocation that is EF1 and PO.
\end{proposition}
\begin{proof}
\emph{The instance.} On the vertices $0,1,2,3$, take the pairs of parallel edges $a,a'$ between $0$ and $1$, $b,b'$ between $0$ and $2$, and $c,c'$ between $0$ and $3$, and the edges $d=12$, $e=13$, and $f=23$. In the order $a,a',b,b',c,c',d,e,f$, agents $1$ and $2$ have costs
\[
(3,1,6,1,1,1,6,6,3),\qquad (6,1,3,1,1,1,6,3,6),
\]
and every other agent has cost $1$ for every edge. For $n=3$, this is the instance. For $n>3$, add $n-3$ copies of the tree $\{a,d,e\}$, using new parallel edges, with cost $10$ per edge for agents $1$ and $2$ and cost $1$ for every other agent. There are $3n$ edges on four vertices and every forest has at most three edges, so in every complete feasible allocation every agent receives a spanning tree.

\emph{An EF1 allocation.} Give the bundles $\{a,b,c\}$, $\{a',b',e\}$, and $\{c',d,f\}$ to agents $1$, $2$, and $3$, respectively, and one added tree to each agent $j\ge4$. Agent $1$ has cost $10$, which drops to $4$ after deleting $b$, and she assigns cost at least $8$ to every other bundle. Agent $2$ has cost $5$, which drops to $2$ after deleting $e$, and she assigns cost at least $3$ to every other bundle. Every other agent assigns cost $3$ to every bundle.

\emph{Efficient allocations.} The following allocations of the nine original edges, together with one added tree for each agent $j\ge4$, give agents $1$ and $2$ the indicated costs:
\[
\begin{array}{c@{\quad}ccc}\toprule
\text{Costs of agents 1 and 2}& X_1&X_2&X_3\\\midrule
(3,7)&\{a',b',c'\}&\{b,c,e\}&\{a,d,f\}\\
(7,3)&\{a,c',f\}&\{a',b',c\}&\{b,d,e\}\\\bottomrule
\end{array}
\]

Suppose that agents $1$ and $2$ both have cost below $7$. Then each of them has at least two edges of $\{a',b',c,c'\}$, the edges of cost $1$ for both of them. A spanning tree contains at most one of the parallel edges $c,c'$, so they split $c$ and $c'$, and therefore also $a'$ and $b'$. If agent $1$ receives $a'$, her third edge must be $f$ and that of agent $2$ must be $e$, leaving the triangle $a,b,d$. If agent $1$ receives $b'$, her third edge must be $a$ and that of agent $2$ must be $b$, leaving the triangle $d,e,f$; in this case, $f$ for agent $1$ would close a triangle on $0,2,3$, and $e$ for agent $2$ would close one on $0,1,3$. Each added tree contributes two further edges on the three vertices of the remaining triangle. The other $n-2$ agents would therefore have to cover $3+2(n-3)>2(n-2)$ edges on these three vertices, although every forest contains at most two of them, which is impossible. Hence at least one of agents $1$ and $2$ has cost at least $7$.

\emph{EF1 fails.} Every agent other than $1$ and $2$ has cost exactly $3$ in every complete feasible allocation, and agents $1$ and $2$ have cost at least $3$ each. Hence every complete feasible allocation is weakly Pareto dominated by one of the two displayed allocations, and in every PO allocation, agents $1$ and $2$ have costs $3$ and $7$ in some order. The agent of cost $3$ holds three edges of cost $1$ to her, which are edges of $\{a',b',c,c'\}$ and therefore cost $1$ also to the other agent of $\{1,2\}$. The agent of cost $7$ holds three edges of costs $1$, $3$, and $3$ to her, since her edge costs lie in $\{1,3,6,10\}$, so she still has cost $4$ after deleting her costliest edge and envies the agent of cost $3$. Hence no PO allocation is EF1.
\end{proof}

\Cref{prop:goods,prop:chores} prove \cref{thm:main}. The matroids in both proofs are not base-orderable. In the goods example, retain one spoke at each of three distinct rim vertices, delete the other spokes, and contract each of the three intervening rim paths to a single edge. This gives $K_4$, which is also a subgraph of the chores example. In $K_4$, consider the spanning trees $\{12,23,34\}$ and $\{13,14,24\}$. For each of $12$ and $34$, the only edge of the second tree with which it can be exchanged while preserving both trees is $14$. Thus no base ordering exists. The claim follows since base-orderable matroids are closed under taking minors~\citep{boninSavitsky2016}. Hence the matroids in our proof lie outside the class of base-orderable matroids, which contains all partition and laminar matroids. This leads to the question of what happens under more structured matroids.

\section{Special Matroid Classes}\label{sec:classes}
We now ask whether additional structure of the matroid restores the compatibility of fairness and efficiency. Partition matroids alone do not suffice (\cref{sec:partition}), but requiring the items of each category to be identical does, even with an arbitrary matroid on each category (\cref{sec:categories}).

\subsection{Partition matroids}\label{sec:partition}
\thmPartition*

Our instances exist for every $n\ge4$. They have just two categories of capacity one and $2n$ chores with costs in $\{1,3,6\}$, and they admit complete feasible EF1 allocations.

\begin{proof}
First let $n=4$. Each agent must receive one chore from each of two categories $A$ and $B$. In each category, chore $p$ is cheap for the pair $P=\{1,2\}$ and chore $q$ is cheap for the pair $Q=\{3,4\}$. The costs are
\[
\begin{array}{c@{\quad}rrrr@{\qquad}rrrr}
\toprule
 &\multicolumn{4}{c}{A}&\multicolumn{4}{c}{B}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
 &p_A&x_A&y_A&q_A&p_B&x_B&y_B&q_B\\ \midrule
1&1&3&6&6&1&3&6&6\\
2&1&6&3&6&1&6&3&6\\
3&6&3&6&1&6&6&3&1\\
4&6&6&3&1&6&3&6&1\\ \bottomrule
\end{array}
\]
In any PO allocation, both $p$ chores go to $P$ and both $q$ chores go to $Q$. Otherwise, exchange a misplaced chore with the chore of either member of its intended pair in the same category. That member strictly benefits, and the former holder was already paying the maximum cost of $6$.

EF1 then forces the two members of $P$ to split the $p$ chores. If one received both, her partner would retain cost at least $3$ after either deletion and would assign cost $2$ to her bundle. The same argument applies to $Q$. Thus each agent receives one cheap chore and one $x$ or $y$ chore. Such allocations exist and are EF1, since each agent can delete her more costly chore and retain cost $1$.

Some agent must pay $6$ for her $x$ or $y$ chore. Otherwise, $P$ receives one $x$ and one $y$, since agent $1$ prefers $x$ in both categories and agent $2$ prefers $y$. This leaves one $x$ and one $y$ for $Q$. Yet for both members of $Q$ to pay $3$, they must receive either $x_A$ and $x_B$ or $y_B$ and $y_A$, a contradiction.

Choose an agent $i$ paying $6$ for an $x$ or $y$ chore. Give her both chores she values at cost $3$ and give her partner both of their cheap chores. If $i\in P$, the remaining two $x$ or $y$ chores have the same letter, so different members of $Q$ assign them cost $3$. If $i\in Q$, they have different letters, so different members of $P$ assign them cost $3$. Give each member of the other pair her cost-$3$ chore and her cheap chore in the opposite category. Agent $i$'s cost falls from $7$ to $6$, her partner's falls from at least $4$ to $2$, and the other two agents each pay $4$, at most what they paid before. This is a complete feasible Pareto improvement.

For $n>4$, add $n-4$ agents and $n-4$ fillers in each category. Original agents pay $6$ per filler. New agents pay $1$ per filler and $6$ per original chore. Giving each new agent two fillers, one per category, extends the EF1 allocation above. In any PO allocation, each new agent must receive two fillers. Otherwise she could exchange an original chore for an original agent's filler in the same category, strictly benefiting herself without hurting the original agent. Thus an EF1 and PO allocation would restrict to one for the original four agents, since any Pareto improvement there extends by leaving the fillers fixed.
\end{proof}

Since EF[1,1] coincides with EF1 for chores, \cref{thm:partition-chores} also rules out EF[1,1] and PO for mixed manna under partition matroids for every $n\ge4$. Even if every agent must see both signs, we can add a third category of capacity one containing $n$ identical goods of value $1/2$ to everyone. All bundle values increase by $1/2$, so Pareto comparisons are unchanged. Every EF1 violation in the chores instance has integer gap at least one after the best deletion, and deleting a good from the other bundle reduces that gap by only $1/2$.

For goods under partition matroids, we are unable to rule out the existence of EF1 and PO allocations, but the combination of EF1 and fPO remains impossible.

\thmFpo*

The proof is in \cref{app:fpo}, which gives such instances for every $n\ge3$. In these instances, every category has capacity one, so the matroids are also laminar, transversal, graphic, regular, split, and strongly base-orderable~\citep{brualdiScrimger1968,takazawaYokoi2019,joswigSchroeter2017}, and the impossibility holds within each of these classes. In contrast, \citet{CooksonShahVerma2026} show that goods under a partition matroid admit fPO allocations in which the envy of every agent disappears after deleting one item from each category of the envied bundle.

\subsection{Supporting weights}\label{sec:weights}
Our results on fPO use the following standard characterization by weighted welfare, in the presence of a matroid constraint and size bounds.

\begin{lemma}\label{lem:poly}
Let $M$ be a matroid and $L\le H$ integers.
\begin{enumerate}
\item[(a)] The complete feasible $(L,H)$-balanced fractional allocations form the convex hull of the complete feasible $(L,H)$-balanced allocations. The same holds for partial allocations.
\item[(b)] A complete feasible $(L,H)$-balanced allocation is fPO among complete feasible $(L,H)$-balanced fractional allocations if and only if, for some $\alpha\in\R^N_{>0}$, it maximizes $\sum_i\alpha_iv_i(x_i)$ over them. The same holds for partial allocations.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), we may assume $0\le L\le H\le m$: replacing $L$ by $\max\{L,0\}$ and $H$ by $\min\{H,m\}$ changes neither side, and if then $L>H$, both sides are empty. Let $Z_i$ be a set of $H-L$ new elements for each agent $i$, and let $M_i$ be the truncation to rank $H$ of the direct sum of a copy of $M$ on $\{i\}\times E$ and the free matroid on $\{i\}\times Z_i$. On the ground set $\Gamma=\bigcup_i\{i\}\times(E\cup Z_i)$, let $M'$ be the direct sum of the matroids $M_i$, and let $M''$ be the partition matroid in which each set $N\times\{g\}$ with $g\in E$ is a category of capacity one and each element of $\{i\}\times Z_i$ forms its own category of capacity one. By the matroid intersection theorem of \citet{Edmonds1971Greedy}, $P(M')\cap P(M'')$ is the convex hull of the incidence vectors of the common independent sets. Let $Q$ be its face on which $z(\{i\}\times(E\cup Z_i))=H$ for every agent $i$ and, in the complete case, $z(N\times\{g\})=1$ for every item $g$; these equations define a face because $z(\{i\}\times(E\cup Z_i))\le H$ and $z(N\times\{g\})\le1$ are valid inequalities. As a face of an integral polytope, $Q$ is integral. We claim that the projection of $Q$ to $N\times E$ is the set of complete (or partial) feasible $(L,H)$-balanced fractional allocations. A point of $Q$ gives agent $i$ total mass $H$, of which at most $|Z_i|=H-L$ lies on dummies, and its restriction to $\{i\}\times E$ lies in $P(M)$. Conversely, such a fractional allocation $x$ extends by giving each agent $i$ mass $H-x_i(E)\in[0,H-L]$, spread evenly over $\{i\}\times Z_i$. For $S\subseteq E$ and $S'\subseteq Z_i$, the extended row of agent $i$ has mass at most $r_M(S)+|S'|$ on $\{i\}\times(S\cup S')$ and total mass $H$, so it lies in $P(M_i)$. An allocation $X$ extends integrally by giving each agent $i$ any $H-|X_i|$ of the elements of $\{i\}\times Z_i$, so integral points correspond to allocations in both directions, which proves (a). Part (b) holds for linear utilities over any polytope~\citep{Geoffrion1968,Isermann1974}.
\end{proof}

\subsection{Categories of identical items}\label{sec:categories}
The instances behind \cref{thm:partition-chores,thm:fpo} have categories that contain items of different values. We now show that EF[1,1] and fPO allocations exist when every agent values the items of each category equally, even with an arbitrary matroid on each category and bounds on bundle sizes.

\begin{definition}[Categories of identical items]\label{def:categories}
An instance has \emph{categories of identical items} if $E$ is partitioned into categories $E_1,\ldots,E_d$ such that $M$ is the direct sum of its restrictions to $E_1,\ldots,E_d$ and $v_i(g)=v_i(g')$ for every agent $i$ and all items $g$ and $g'$ in the same category.
\end{definition}

A complete feasible $(L,H)$-balanced allocation can exist only if $L\le\lfloor m/n\rfloor\le\lceil m/n\rceil\le H$.

\thmCategories*

By \cref{lem:poly}, the hypotheses of \cref{thm:categories} are equivalent to the existence of a complete, respectively partial, feasible $(L,H)$-balanced fractional allocation. In the partial version, an item that every agent values negatively is allocated to an agent only if removing it from her bundle would violate the lower bound $L$, since otherwise removing it would be a Pareto improvement. Both versions require the Pareto competitors to obey the same bounds as the output. Without this requirement, the conclusion can fail even for goods: with two agents, two items forming a single category with the free matroid, and $(L,H)=(1,2)$, suppose that agent $1$ values each item at $1$ and agent $2$ values each item at $0$. Every complete feasible $(1,2)$-balanced allocation gives each agent one item, and giving both items to agent $1$ is a Pareto improvement that violates the lower bound.

In an instance of \emph{goods with copies}, each good $j$ has $c_j$ identical copies, every agent values all copies of a good equally, and no agent may receive two copies of the same good~\citep{GafniEtAl2023Copies}. The copies of each good then form a category with the uniform matroid of rank one, so the instance has categories of identical items. A complete feasible allocation exists if and only if $c_j\le n$ for every good $j$.

\begin{corollary}\label{cor:copies}
If an instance of goods with copies admits a complete feasible $(L,H)$-balanced allocation, then it admits one that is EF1 and fPO among complete feasible $(L,H)$-balanced fractional allocations.
\end{corollary}

For $(L,H)=(0,m)$, \cref{cor:copies} answers the question of \citet{CooksonEbadianShah2025} for goods with copies, with fPO in place of PO. A complete feasible balanced allocation exists under any matroid whenever a complete feasible allocation exists: averaging a complete feasible allocation over all permutations of the agents gives a complete feasible balanced fractional allocation, and \cref{lem:poly} yields an integral one. Hence \cref{cor:copies} also gives balanced EF1 allocations that are fPO among complete feasible balanced fractional allocations.

\citet{Shah2026Chores} independently proves the case $(L,H)=(0,m)$ of \cref{cor:copies} for rational values. Both proofs find common welfare weights at which every agent has a welfare-maximizing allocation that is favorable to her, but they differ in how these allocations are chosen and used. Following \citet{Mahara2026Chores}, he selects for each agent an allocation in which her bundle has the lowest price, up to a correction for agents with large weights, perturbs the values so that the ties at positive prices form a forest, and combines the $n$ allocations into a new one by moving copies between agents. Following \citet{CooksonShahVerma2026}, we select the allocations by the envy that remains after deletions, and price interlacing shows that one of them is already EF[1,1], so no rounding is needed.

A uniform matroid of rank $r$ only bounds the size of every bundle by $r$. Its $(L,H)$-balanced feasible allocations, integral or fractional, are therefore those of the free matroid with bounds $(L,\min\{H,r\})$, and the free matroid is the direct sum of its restrictions to single items, which form categories of identical items. Thus \cref{thm:categories} recovers the result of \citet{CooksonShahVerma2026Addendum} for bounds on bundle sizes:

\begin{corollary}\label{cor:uniform}
If an instance under a uniform matroid admits a complete feasible $(L,H)$-balanced allocation, then it admits one that is EF[1,1] and fPO among complete feasible $(L,H)$-balanced fractional allocations.
\end{corollary}

In \emph{course allocation}, the agents are students with nonnegative additive values for courses, course $h$ has $c_h$ identical seats, a student takes at most one seat in each course, her course load must lie in $[L,H]$, and seats may remain vacant. This is an instance with categories of identical items in which partial allocations are allowed: the seats of each course form a category with the uniform matroid of rank one. \citet{Shah2024CourseQuestion} asks whether EF1 and PO allocations always exist when $L=0$.

\begin{corollary}\label{cor:courses}
If a course allocation instance admits a partial feasible $(L,H)$-balanced allocation, then it admits one that is EF1 and fPO among partial feasible $(L,H)$-balanced fractional allocations.
\end{corollary}

For $L=0$, the empty allocation shows that the hypothesis always holds. Thus EF1 and fPO allocations exist even when the total number of seats exceeds the total course load $nH$ that the students can take.

\paragraph{Computation.} The proof of \cref{thm:categories} also yields the complexity of computing the allocations that it guarantees. The hardness holds even without matroid constraints, by a result of \citet{CooksonShahVerma2026} for balanced allocations.

\begin{proposition}\label{prop:computation}
Suppose that the items are listed explicitly, the values are rational, and independence can be tested in polynomial time. Then computing an allocation as in \cref{thm:categories}, complete or partial, is PPAD-complete, and it can be done in polynomial time for every fixed number of agents.
\end{proposition}

We prove \cref{prop:computation} in \cref{sec:computation}. The running time is $(n(m+1))^{O(n)}$ times a polynomial in the input length.

\paragraph{Related work.} \citet{GafniEtAl2023Copies} study allocations of all copies in which every agent receives at most one copy of each good, and compare Pareto efficiency among such allocations. In course allocation, the approximate competitive equilibrium from equal incomes of \citet{Budish2011} bounds envy by one course for sufficiently close budgets and is Pareto efficient with respect to the supplies induced by approximate market clearing, which may differ from the course capacities; \citet{BudishEtAl2017} describe a large-scale implementation. \citet{NguyenTeytelboymVardi2025} obtain ex post EF1 with suitably concentrated budgets and efficiency at adjusted supplies.

The proof of \cref{thm:categories} has three steps. We first prove the result for types of identical copies with per-agent caps and equal bundle sizes (\cref{sec:types}), adapting the argument of \citet{CooksonShahVerma2026}. We then replace each category, with its arbitrary matroid, by such types without changing the attainable numbers of items that each agent receives from it (\cref{sec:counts}). Finally, a zero-valued dummy type turns arbitrary bounds $(L,H)$ into equal bundle sizes (\cref{sec:padding}).

\subsubsection{Types with per-agent caps}\label{sec:types}
A \emph{type} $t\in\cT$ has an integer supply $m_t\ge0$ and an integer per-agent cap $u_t\ge0$, and agent $i$ values each of its identical copies at $v_i(t)\in\R$. For an integer $k\ge0$, let $P$ be the set of $x\in\R^{N\times\cT}$ with
\begin{equation}\label{eq:copy}
0\le x_{it}\le u_t,\qquad \sum_{t\in\cT}x_{it}=k\quad(i\in N),\qquad \sum_{i\in N}x_{it}\bowtie_t m_t\quad(t\in\cT),
\end{equation}
where each relation $\bowtie_t$ is either $=$ or $\le$, and assume that $P$ is nonempty. We identify an integral row with the multiset of its copies and define $D_i$ for multisets as in \cref{sec:model}. For $\alpha\in\R^N$, let $W_\alpha(x)=\sum_{i,t}\alpha_iv_i(t)x_{it}$. Types with zero cap or zero supply have no copies in any point of $P$ and may be removed. If $k=0$, every row is empty, so we assume $k\ge1$.

\begin{lemma}\label{lem:capped}
Some integral point of $P$ is EF[1,1] and maximizes $W_\alpha$ over $P$ for some $\alpha\in\R^N_{>0}$. In particular, it is fPO among the points of $P$.
\end{lemma}

\paragraph{Supporting prices.} Consider the network with a source, a node for every type, a node for every agent, and a sink. The arc from the source to type $t$ has upper bound $m_t$ and lower bound $m_t$ or $0$ according to $\bowtie_t$, the arc from type $t$ to agent $i$ has capacity $u_t$, and the arc from agent $i$ to the sink carries exactly $k$ units. The points of $P$ are the flows in this network. The arc-node incidence matrix is totally unimodular and all bounds are integral, so $P$ is the convex hull of its integral points~\citep{HoffmanKruskal1956}. The same holds after imposing further integral bounds on the arcs, which we use below.

For $\alpha$ in the unit simplex, consider row potentials $-c_i$ and type prices $p_t$, where $p_t$ is free if $\bowtie_t$ is equality and $p_t\ge0$ otherwise. By linear programming duality~\citep{GaleKuhnTucker1951}, the maximum of $W_\alpha$ over $P$ equals the minimum of
\begin{equation}\label{eq:dual}
\Phi_\alpha(c,p)=\sum_tm_tp_t-k\sum_ic_i+\sum_{i,t}u_t\pos{\alpha_iv_i(t)-p_t+c_i},
\end{equation}
since the dual multiplier of $x_{it}\le u_t$ can be taken to be the positive part in~\eqref{eq:dual}. Let $b_{it}=\alpha_iv_i(t)-p_t+c_i$. For every optimal $x$ and every optimal $(c,p)$,
\begin{equation}\label{eq:slack}
b_{it}>0\implies x_{it}=u_t,\qquad b_{it}<0\implies x_{it}=0.
\end{equation}
Indeed, the duality gap is the sum of the terms $p_t(m_t-\sum_ix_{it})$ over the types for which $\bowtie_t$ is $\le$ and the terms $(u_t-x_{it})\pos{b_{it}}+x_{it}\pos{-b_{it}}$ over all $i$ and $t$, and every term is nonnegative.

We need approximately optimal prices that depend continuously on $\alpha$. A single compact box contains a minimizer of~\eqref{eq:dual} for every $\alpha$ in the simplex. To see this, restore the cap multipliers to obtain a linear program, split the free variables, and add slack variables. In this standard form, the constraint matrix is fixed and the right-hand side is bounded over the simplex. Among the optimal solutions, choose one of smallest support. If its support columns were linearly dependent, then moving along a dependence in either direction would keep the objective constant by optimality, and moving in a direction that decreases some positive coordinate until the first coordinate vanishes would contradict the minimality of the support. Thus the support columns are linearly independent. There are finitely many independent sets of columns, each with a fixed left inverse, so these solutions, and the prices and potentials recovered from them, are uniformly bounded. On this box, intersected with the sign constraints on $p$, minimize $\Phi_\alpha+\lambda\|(c,p)\|^2$ for $\lambda>0$. By strict convexity, the minimizer is unique, and by compactness, it depends continuously on $\alpha$. Comparing with a minimizer of $\Phi_\alpha$ in the box shows that its value of $\Phi_\alpha$ exceeds the minimum by $O(\lambda)$, uniformly in $\alpha$.

\paragraph{Interlacing at common prices.} For an integral row $S$ and $1\le a\le k$, let $\tau_a(S)$ be the sum of the $a$ highest prices of the copies in $S$. At the chosen prices and for $\epsilon>0$, consider the integral points of $P$ that maximize the score
\begin{equation}\label{eq:score}
W_\alpha(X)+\epsilon\sum_{i\in N}\sum_{a=1}^k\tau_a(X_i).
\end{equation}
The second term is bounded uniformly over the box, so since $P$ is the convex hull of its integral points, every score maximizer is within $\kappa\epsilon$ of the maximum of $W_\alpha$ over $P$, for a constant $\kappa$ that depends only on the instance. For each integral point, the score is continuous in the prices, also at ties.

\begin{lemma}\label{lem:interlace}
Let $A$ and $B$ be score maximizers at the same parameters, and let $(a_1,\ldots,a_k)$ and $(b_1,\ldots,b_k)$ be the prices of the copies in the rows of a fixed agent in $A$ and $B$, in weakly decreasing order. Then $a_{s+1}\le b_s$ and $b_{s+1}\le a_s$ for every $s<k$.
\end{lemma}
\begin{proof}
Order the types by weakly decreasing price, breaking ties arbitrarily. At $z=(A+B)/2$, require every prefix of every row in this order to contain a number of copies between the floor and the ceiling of its number in $z$. Also bound every entry and every column total between its values in $A$ and $B$. This system defines an integral network: for every agent, route the inflow of each successive type into the next node of a path, with the bounds of the corresponding prefix on the outgoing arc, and keep the entry and column bounds on the corresponding input arcs. The midpoint $z$ is feasible, so there is an integral point $A'$. Its reflection $B'=A+B-A'$ satisfies every bound, including the bounds on unused supply, since every imposed interval is symmetric about the midpoint. Hence both $A'$ and $B'$ are integral points of $P$.

At every price threshold, the numbers of copies above the threshold in the two new rows of an agent differ by at most one. Therefore, for each row and each $a$, the two new top-$a$ sums together equal the sum of the $2a$ highest prices in the pooled list of the two rows: an excluded entry in one list that strictly exceeded an included entry in the other would give at least $a+1$ entries above some threshold in the former list and at most $a-1$ in the latter. The original pair of rows cannot exceed this pooled sum. The pooled lists and the combined welfare are unchanged, since $A'+B'=A+B$. Optimality of $A$ and $B$ therefore forces equality in every top-$a$ comparison. If $a_{s+1}>b_s$, then the top-$s$ lists of $A$ and $B$ omit a strictly better pooled entry than one that they include, contradicting equality. The other inequality follows by exchanging the two rows.
\end{proof}

\paragraph{The signed comparison with caps.} The next lemma is where caps and signs interact. A strictly positive premium $b_{it}$ in~\eqref{eq:slack} forces every optimal allocation to give agent $i$ all $u_t$ allowed copies of type $t$, and the other types held by agent $i$ have $b_{it}=0$. This separates the copies in her bundle whose deletion is harmless from those whose deletion could forfeit part of the premium.

\begin{lemma}\label{lem:prices}
Suppose that a nonempty finite family $\mathcal W$ of integral points of $P$ maximizes $W_\alpha$ for some $\alpha\in\R^N_{>0}$, has a common optimal dual solution $(c,p)$, and has pairwise interlacing price lists as in \cref{lem:interlace}. There are numbers $\beta_i$ such that for every $X\in\mathcal W$ and all distinct agents $i$ and $j$,
\[
\alpha_if_{ij}(X)\le\beta_j-\beta_i,\qquad\text{where }f_{ij}(X)=v_i(X_j)-v_i(X_i)-D_i(X_i,X_j).
\]
\end{lemma}
\begin{proof}
For each agent $i$, call a type \emph{fixed} if $b_{it}>0$; every member of $\mathcal W$ gives agent $i$ exactly $u_t$ copies of every fixed type. For $X\in\mathcal W$, let $\Pi_i(X)=p(X_i)$ be the total price of the copies in $X_i$ and $\hat p_i(X)$ the highest price of a copy in $X_i$. Let $\check p_i(X)$ be the lowest price of a copy in $X_i$ of a type that is not fixed if such a copy exists, and $\hat p_i(X)$ otherwise. Set
\[
\ell_i(X)=\Pi_i(X)-\hat p_i(X),\qquad U_i(X)=\Pi_i(X)-\check p_i(X).
\]
We claim that $\ell_i(A)\le U_i(B)$ for all $A,B\in\mathcal W$. In both price lists, erase the common multiset of copies of fixed types. Interlacing is equivalent to the property that the two numbers of entries above every threshold differ by at most one, so it survives erasing common entries. The residual lists have equal lengths. If both are empty, the two rows are the same multiset and the claim holds with equality. Otherwise, by termwise interlacing, the residual sum of $A$ minus its largest entry is at most the residual sum of $B$ minus its smallest entry. Restoring the erased prices on both sides, and using that $\hat p_i(A)$ is at least the largest residual entry of $A$, proves the claim. Thus we can choose $\beta_i$ with $\max_X\ell_i(X)\le\beta_i\le\min_XU_i(X)$.

Now fix $X\in\mathcal W$ and distinct agents $i$ and $j$. Delete a copy of highest price from $X_j$, and call the remainder $Y$. If $X_i$ contains a copy of a type that is not fixed, delete such a copy of lowest price. If every copy in $X_i$ has a fixed type, choose a type of which $X_i$ has more copies than $Y$, and delete one of these copies; such a type exists because $|X_i|=k>|Y|$. In both cases, call the remaining own bundle $Z$. The deleted own copy has price at most $\check p_i(X)$, so $p(Z)\ge U_i(X)$. For every fixed type $t$, $Y_t\le Z_t$, since $X_i$ held all $u_t$ allowed copies of type $t$ and lost one only if it had strictly more copies than $Y$. For every type with $b_{it}<0$, $Z_t=0$ by~\eqref{eq:slack}. Therefore $\sum_tb_{it}(Y_t-Z_t)\le0$. Both remainders have $k-1$ copies, so the row potential cancels regardless of its sign, and
\[
\alpha_i\bigl(v_i(Y)-v_i(Z)\bigr)=p(Y)-p(Z)+\sum_tb_{it}(Y_t-Z_t)\le\ell_j(X)-U_i(X)\le\beta_j-\beta_i.
\]
The residual envy after any optional deletions is at least $f_{ij}(X)$, so $\alpha_if_{ij}(X)\le\alpha_i(v_i(Y)-v_i(Z))$, since restoring a deleted copy that is a chore in $X_j$, a good in $X_i$, or worth zero does not increase the residual envy. This proves the lemma.
\end{proof}

\paragraph{Weights and a single fair witness.} We now prove \cref{lem:capped}. Fix $\gamma>0$, and for $w$ in the unit simplex and $0<\rho<1/n$, let $\alpha_i=\rho+(1-n\rho)w_i$. For an integral score maximizer $X$, define flows and divergences
\[
\phi_{ij}(X)=\pos{\alpha_if_{ij}(X)+\gamma(\alpha_j-\alpha_i)},\qquad d_i(X)=\sum_{j\ne i}\bigl(\phi_{ij}(X)-\phi_{ji}(X)\bigr).
\]
Give $w$ the label $i$ if some score maximizer at $w$ has $i$ as an agent of minimum divergence. The label sets are closed: along a convergent sequence of points with a given label, we may keep the witness fixed by finiteness, and its score and all comparisons of divergences are continuous. The label sets cover the simplex.

Let $V\ge1$ bound $|f_{ij}(X)|$ and $|v_i(X_j)-v_i(X_i)|$ over all integral points $X$ of $P$. If $w_i=0$, then $\alpha_i=\rho$, and some agent $h$ has $\alpha_h\ge1/n$, so $\phi_{ih}\ge\gamma(1/n-\rho)-\rho V$. Exchanging the entire rows of $i$ and any agent $j$ in $X$ preserves~\eqref{eq:copy}, including all column totals, so near-optimality gives $\alpha_j(v_j(X_i)-v_j(X_j))\le\kappa\epsilon+\rho V$. The term $\gamma(\alpha_i-\alpha_j)$ is nonpositive, and $f_{ji}$ is at most the raw envy, so $\phi_{ji}\le\kappa\epsilon+\rho V$. For $n\ge2$, choose $\rho$ small enough that $\gamma(1/n-\rho)>n\rho V$, and then $\epsilon$ small enough that $d_i>0$ for every agent $i$ with $w_i=0$; these choices are uniform in the prices and in $w$. Since the divergences sum to zero, on every face of the simplex every label of minimum divergence lies in the support of the face. For $n=1$, the cover property suffices. By the lemma of Knaster, Kuratowski, and Mazurkiewicz~\citep{KKM1929}, there are a single $w$ and score maximizers $X^1,\ldots,X^n$ at its parameters such that agent $i$ has minimum divergence in $X^i$ for every $i$.

Keep $\gamma$ and $\rho$ fixed, and send $\epsilon$ and $\lambda$ to zero along a sequence that satisfies the above choice of $\epsilon$. Pass to a subsequence along which the tuple of integral witnesses is fixed and the weights and the boxed dual solutions converge. The maximum welfare is a maximum of finitely many linear functions and hence continuous, so the welfare-gap estimate makes every witness exactly optimal at the limiting weights, whose coordinates are at least $\rho$. The dual-gap estimate and continuity of~\eqref{eq:dual} make the limiting dual solution optimal. The minimum-divergence inequalities persist, and so does \cref{lem:interlace}, since the order statistics of finite lists are continuous. Thus \cref{lem:prices} applies to the limiting witnesses.

Across these witnesses, every arc $i\to j$ with positive flow strictly increases $\beta_i+\gamma\alpha_i$, so the union of these arcs is acyclic. Let $a$ be a source of this union. In $X^a$, agent $a$ has no incoming flow and minimum divergence, so all divergences in $X^a$ are nonnegative and, since they sum to zero, all are zero. An acyclic graph with nonnegative flows and zero divergences has zero flow on every arc, as one sees by successively deleting sources. Hence $f_{ij}(X^a)\le\gamma(1-\alpha_j/\alpha_i)\le\gamma$ for all distinct agents $i$ and $j$. Finally, let $\gamma$ tend to zero. Some integral point recurs along a subsequence, and it satisfies $f_{ij}\le0$ for all distinct agents, that is, it is EF[1,1]. At each occurrence, it maximizes $W_\alpha$ for strictly positive weights $\alpha$, which proves \cref{lem:capped}.

\subsubsection{From categories to types}\label{sec:counts}
Fix a category $C=E_h$, let $r$ be the rank function of the restriction of $M$ to $C$, and let $a_i$ be the number, or mass, of items of $C$ assigned to agent $i$. The contribution of $C$ to the value of agent $i$'s bundle for an agent $j$ is exactly $v_j(g)a_i$ for any $g\in C$, whatever the sign of $v_j(g)$. Write $a(I)=\sum_{i\in I}a_i$ for $I\subseteq N$, and let
\begin{equation}\label{eq:F}
F(s)=\min_{S\subseteq C}\bigl(|C\setminus S|+s\,r(S)\bigr),\qquad 0\le s\le n.
\end{equation}

\begin{lemma}\label{lem:counts}
Every feasible partial fractional assignment of the items of $C$ has $a\ge0$ and $a(I)\le F(|I|)$ for all $I\subseteq N$. Conversely, every integral vector $a$ satisfying these conditions is realized by disjoint independent sets of exactly the sizes $a_i$. A fractional or integral assignment is complete if and only if moreover $a(N)=|C|$.
\end{lemma}
The second statement is a theorem of \citet{EdmondsFulkerson1965} on disjoint independent sets of prescribed sizes; we include a short proof.
\begin{proof}
For a fractional assignment and $S\subseteq C$, the agents in $I$ receive in total at most $|C\setminus S|$ outside $S$, by the column bounds, and at most $|I|\,r(S)$ inside $S$, by the rank inequalities of their rows. Minimizing over $S$ gives the first claim.

For an integral vector $a$, take, for each agent $i$, the truncation of the restriction of $M$ to $C$ at rank $a_i$. By the matroid union theorem~\citep{EdmondsFulkerson1965}, the maximum size of a union of independent sets of these truncations is
\[
\min_{S\subseteq C}\Bigl(|C\setminus S|+\sum_i\min\{a_i,r(S)\}\Bigr).
\]
For a fixed $S$, let $I=\{i:a_i>r(S)\}$. The hypothesis and~\eqref{eq:F} give $\sum_i\pos{a_i-r(S)}=a(I)-|I|\,r(S)\le|C\setminus S|$. Thus every expression in the minimum is at least $\sum_ia_i$, which is also an upper bound by truncation. A union of this size consists of disjoint sets of sizes exactly $a_i$. Finally, a total of $|C|$ leaves no item unassigned.
\end{proof}

The sequence $F$ is nondecreasing and concave, since the right side of~\eqref{eq:F} is a pointwise minimum of affine functions with nonnegative slopes on the interval $[0,n]$. Since $F(0)=0$, its integer increments $\Delta_s=F(s)-F(s-1)$ are nonnegative and nonincreasing; they are the first $n$ parts of the rank partition of the category~\citep{DiasDaSilva1990}. Let $\Delta_{n+1}=0$ and $u_s=\Delta_s-\Delta_{s+1}$, and for every $s$ with $u_s>0$, introduce a virtual type of supply $m_s=s\,u_s$ and per-agent cap $u_s$, whose copies every agent values like the items of $C$. For $0\le k\le n$,
\begin{equation}\label{eq:supply}
\sum_s\min\{m_s,k\,u_s\}=\sum_su_s\min\{s,k\}=F(k),
\end{equation}
since both sides vanish for $k=0$ and their increments equal $\sum_{s\ge k}u_s=\Delta_k$ for $k\ge1$.

These virtual types, with supplies that need not be used up, can deliver exactly the row totals $a_i$ if and only if $a\ge0$ and $a(I)\le F(|I|)$ for every $I\subseteq N$. Indeed, connect a source to every virtual type $s$ with capacity $m_s$, every virtual type to every agent with capacity $u_s$, and every agent $i$ to a sink with capacity $a_i$. For a fixed set $I$ of agents on the sink side of a cut, the cheapest such cut places every type on its cheaper side and has capacity $a(N\setminus I)+\sum_s\min\{m_s,|I|\,u_s\}$. By the max-flow min-cut theorem~\citep{FordFulkerson1956} and the integrality of the network~\citep{HoffmanKruskal1956}, together with~\eqref{eq:supply}, all demands can be met exactly when the stated inequalities hold, and integral demands are met by integral flows. If the category admits a complete assignment, then \cref{lem:counts} gives $F(n)\ge|C|$ and $S=\varnothing$ in~\eqref{eq:F} gives $F(n)\le|C|$, so the total virtual supply is $F(n)=|C|$ and a total demand of $|C|$ uses up every virtual supply. With free disposal, $F(n)$ can be smaller than $|C|$; it is the maximum number of items of $C$ that can be assigned.

Apply this construction to every category, with separate virtual types. Every feasible fractional allocation maps to an assignment of virtual copies with the same totals for every agent and category, so all bundle sizes and all values of bundles are preserved. Conversely, every integral assignment of virtual copies lifts, by \cref{lem:counts} in every category, to a feasible allocation with the same totals, since the direct sum makes the union of independent sets of different categories independent. Finally, consider a fractional assignment of virtual copies with the original bounds $L\le x_i(E)\le H$ on the rows. Its network has a single outgoing arc for every agent, with bounds $L$ and $H$, and arcs from the source to the types with fixed or upper-bounded supplies. This network is integral, so the fractional assignment is a convex combination of integral assignments obeying the same bounds. Lifting each of them and taking the same convex combination gives a feasible fractional allocation with the same totals. Hence the two representations have the same attainable totals and the same attainable utility vectors, both integral and fractional, and an allocation is fPO in one representation if and only if its image is fPO in the other. Matched integral totals also agree on the presence of items of every category in every bundle, which is all that $D_i$ depends on.

\subsubsection{Size bounds and conclusion of the proof}\label{sec:padding}
Replace $L$ by $\max\{L,0\}$ and $H$ by $\min\{H,m\}$; this changes neither the integral nor the fractional allocations in question, and the hypothesis ensures $L\le H$. After the reduction of \cref{sec:counts}, set $k=H$, add one zero-valued dummy type with per-agent cap $H-L$, and require every row to have exactly $H$ copies. A real row with $s_i$ copies extends uniquely, at the level of totals, by $H-s_i$ dummy copies, and $H-s_i\in[0,H-L]$ exactly when $L\le s_i\le H$. For complete allocations, give the dummy type the compulsory supply $nH-m$, since the real rows have $m$ copies in total. With free disposal, give the dummy type the upper bound $n(H-L)$ on its supply, which accommodates every vector of deficits.

Adding dummy copies and deleting them are inverse maps between the fractional points of the original and the padded instances, and also between their integral points. Every agent's value for every bundle is unchanged. Inserting or removing a zero-valued copy changes neither maximum in the definition of $D_i$, also for an otherwise empty bundle, so deleting a dummy copy in the comparison of \cref{lem:prices} amounts to deleting no real item. Hence EF[1,1] and fPO are preserved in both directions. \Cref{lem:capped} gives an EF[1,1] integral point of the padded instance that maximizes welfare for strictly positive weights. Removing its dummy copies and lifting its totals as in \cref{sec:counts} gives a feasible $(L,H)$-balanced allocation, complete or partial as required, that is EF[1,1]. A fractional Pareto improvement over it within the relevant set of fractional allocations would map to a fractional Pareto improvement in the padded instance and contradict the maximality of its weighted welfare. This proves \cref{thm:categories}, including the case $H=0$.

\subsubsection{Computation}\label{sec:computation}
We now prove \cref{prop:computation}. Our proof of membership in PPAD follows the approach of \citet{CooksonShahVerma2026}. We recover exact optimality from witnesses for a perturbed objective through determinant bounds, as do \citet{Shah2026Chores,Shah2026Frontier}, but remove two perturbations one after the other. For a fixed number of agents, we perturb the objective to bound the number of ties and then enumerate the possible orderings of the scores, as do \citet{CooksonShahVerma2026}, who build on \citet{Mahara2026Chores}; \citet{IgarashiMeunier2026} also perturb the objective, to bound the dimension of the optimal face for all welfare weights.

\begin{proof}[Proof of \cref{prop:computation}]
Let $\ell$ be the input length. \citet{CooksonShahVerma2026} prove PPAD-hardness even for the free matroid and $L=H=m/n$ with $n\mid m$. These bounds force completeness even when partial allocations are allowed.

The reductions in \cref{sec:counts,sec:padding} take polynomial time. Indeed, a matroid union algorithm~\citep{Cunningham1986} computes $F(s)$ by taking $s$ copies of the restriction to each category and realizes the prescribed sizes in \cref{lem:counts} by taking the indicated truncations. After padding, $k\le m$ and $|\cT|\le m+1$, since the total supply of the real types is at most $m$. Feasibility can be checked by the resulting flow network, after checking $F(n)=|C|$ for every category $C$ in the complete case. We therefore work with~\eqref{eq:copy}. We may assume $n\ge2$ and $k\ge1$, since otherwise maximizing unweighted welfare suffices. Scale all values by a common positive denominator to make them integers of polynomial encoding length.

\paragraph{Perturbing welfare.}
We prove a slightly stronger guarantee that will also yield the fixed-agent algorithm. Let $R(X)=\sum_{i,t}r_{it}X_{it}$ for arbitrary integers $r_{it}$ of polynomial encoding length. We will find an EF[1,1] integral point of $P$ that maximizes $W_\alpha$ for some strictly positive weights and also maximizes $W_{\alpha'}+\delta R$ for some strictly positive weights $\alpha'$ and a prescribed sufficiently small $\delta>0$.

Let $\tau_a^i(S)$ be the sum of the $a$ highest values to agent $i$ of copies in $S$, and let $T(X)=\sum_i\sum_{a=1}^k\tau_a^i(X_i)$. For $\delta,\epsilon>0$, use the score
\[
W_\alpha(X)+\delta R(X)+\epsilon T(X).
\]
An integral score maximizer can be computed in polynomial time. Replace each arc from type $t$ to agent $i$ by an arc of capacity $u_t$ to a node $(i,t)$, and connect this node to each of $k$ unit-capacity slots of agent $i$, each of which must receive one unit. Give the arc to slot $s$ reward $\alpha_iv_i(t)+\delta r_{it}+\epsilon(k-s+1)v_i(t)$. By the rearrangement inequality, the maximum reward for a fixed allocation equals its score. The network is integral.

For any two score maximizers, the lists of each agent's own values interlace. Indeed, the proof of \cref{lem:interlace} applies verbatim upon ordering the types separately for each agent $i$ by decreasing $v_i(t)$. The prefix network allows these different orders, and the linear objective $W_\alpha+\delta R$ is preserved in the sum of the two new allocations.

\paragraph{Computing common witnesses.}
Let $U=\max\{1,\max_{i,t}|v_i(t)|\}$ and $V=(2k+2)U$. Use the weights, flows, and divergences from the proof of \cref{lem:capped}, with $\gamma=1/2$ and $\rho=1/(2n(1+2nV))$. Choose $\delta,\epsilon$ small enough that
\[
2\delta nk\max_{i,t}|r_{it}|+2\epsilon nk^2U\le 1/(8n^2).
\]
Every score maximizer is then within $1/(8n^2)$ of maximum welfare. At a rational simplex point $w$, compute a score maximizer and label $w$ by an agent of minimum divergence, breaking all ties deterministically. The boundary argument in the proof of \cref{lem:capped} gives, whenever $w_i=0$,
\[
d_i\ge\gamma(1/n-\rho)-n\rho V-(n-1)/(8n^2)=1/(4n)-(n-1)/(8n^2)>0.
\]
Thus the label belongs to the support of $w$.

We apply the computational KKM lemma of \citet{CooksonShahVerma2026}. It places the search for a common point with a witness for every label in PPAD if, for every queried rational point, we can compute in polynomial time a label in its support, a witness, and a rational polyhedron whose projection onto the simplex contains the point and certifies the witness throughout, where the description length of the polyhedron is bounded independently of the point. For each query, record the chosen integral flow, its label, and the signs of the arguments of all positive parts defining $\phi_{ij}$. Consider the polyhedron in $(w,\delta,\epsilon)$ and auxiliary variables obtained by requiring $w$ to belong to the simplex, $0\le\delta,\epsilon\le1$, and the following conditions. Require dual feasibility for the score-maximizing flow problem and equality of the dual objective with the reward of the recorded flow. Impose the recorded signs weakly and require the recorded label to minimize divergence, replacing each positive part by its argument or zero according to its recorded sign.

All these constraints are linear, since the flow is fixed and the arc rewards are affine in $(w,\delta,\epsilon)$. Their number and coefficient encoding lengths have polynomial bounds independent of the query point. At the chosen $\delta,\epsilon$, this polyhedron certifies the witness throughout its projection onto the simplex and contains the query point in that projection. The computational KKM lemma therefore gives, in PPAD, a common $w$ and score maximizers $X^1,\ldots,X^n$ such that $i$ minimizes divergence in $X^i$ for each $i$.

\paragraph{Removing the perturbations.}
We specify the parameters so that the same witnesses persist when the perturbations are removed, allowing the weights to change. Consider any intersection of $n$ of the preceding polyhedra, sharing $(w,\delta,\epsilon)$ and using separate auxiliary variables. For any linear program below that minimizes a nonnegative coordinate over such an intersection, a positive optimum is at least $1/(D!B^D)$ if its standard form after clearing denominators has at most $D$ rows and integer coefficients of magnitude at most $B$. This follows from Cramer's rule at an optimal basic feasible solution. Uniform bounds $D$ and $\log B$ polynomial in the input length are computable from the network dimensions and coefficient bounds above, independently of the recorded witnesses.

First choose $\delta>0$ below this lower bound for minimizing $\delta$ with $\epsilon=0$. Next choose $\epsilon>0$ below the corresponding lower bound for minimizing $\epsilon$ with $\delta$ fixed at its chosen value. Both can be chosen as inverse powers of two of polynomial encoding length satisfying the preceding welfare-gap bound.

For the witnesses returned by computational KKM, minimizing $\epsilon$ with $\delta$ fixed must now give zero, since the optimum is at most the chosen $\epsilon$. Thus all witnesses maximize $W_{\alpha'}+\delta R$ at common weights $\alpha'$. Next, minimizing $\delta$ with $\epsilon=0$ must likewise give zero. Hence all witnesses maximize $W_\alpha$ at common weights $\alpha_i\ge\rho$, and the minimum-divergence conditions still hold at these weights.

Choose any optimal dual solution $(c,p)$ for these last weights. For each agent $i$, erase from every row all copies of types with $b_{it}>0$. By~\eqref{eq:slack}, the erased multiset is common to all witnesses. The remaining own-value lists still interlace, since erasing common entries preserves the threshold characterization of interlacing. Every remaining copy satisfies $p_t=\alpha_iv_i(t)+c_i$, so its price is a strictly increasing affine function of its value to agent $i$. The remaining price lists therefore interlace, and restoring the common erased prices preserves interlacing.

Consequently, \cref{lem:prices} applies. By the source argument in the proof of \cref{lem:capped}, some $X^a$ satisfies $f_{ij}(X^a)\le\gamma=1/2$ for all distinct $i,j$. Since these residuals are integers, $X^a$ is EF[1,1]. We find such a witness by checking all $n$ witnesses. Each is fPO by its positive welfare weights. This proves PPAD membership and the stronger guarantee stated above. Solutions are polynomial-time verifiable, since fractional Pareto improvements can be tested by linear programming over $P$.

\paragraph{A fixed number of agents.}
Choose a bijection $e:N\times\cT\to[n|\cT|]$, let $b=(2n+1)!U^{2n}+1$, and set $r_{it}=b^{e(i,t)}$. These integers have polynomial encoding length. We enumerate all integral maximizers of $W_{\alpha'}+\delta R$ over $P$ as $\alpha'$ ranges over the strictly positive unit simplex.

For row potentials $-c_i$, define the scores $q_{it}=\alpha'_iv_i(t)+c_i+\delta r_{it}$. For each type with $\bowtie_t$ equal to $\le$, introduce an additional recipient $0$ of score zero and capacity $m_t$, representing unused supply. By the duality argument of~\eqref{eq:dual}--\eqref{eq:slack}, every optimum admits row potentials for which each column distributes its supply greedily in decreasing order of these scores, subject to the caps. In particular, the total assigned to each group of tied recipients is determined by the score ordering.

We claim that, over all columns, the sum of $|G|-1$ over groups $G$ of tied recipients is at most $2n$. In each group, choose a center, choosing recipient $0$ if present, and equate its score to that of every other member. Each equation has the form
\[
a\cdot(\alpha',c)=\delta(r_{jt}-r_{it}),
\]
where $j$ is the center, $r_{0t}=0$, and $a$ is integral with entries of magnitude at most $U$. If there were more than $2n$ equations, a minimally dependent subset of their coefficient rows would have size at most $2n+1$. The signed minors of a full-column-rank submatrix of these rows give a nonzero integer dependence with coefficients of magnitude at most $(2n)!U^{2n}$.

Applying this dependence to the right-hand sides and dividing by $\delta$ gives a vanishing integer combination of distinct powers of $b$, with every coefficient of magnitude at most $(2n+1)!U^{2n}<b$. At least one coefficient is nonzero, since each noncenter recipient in a group occurs in exactly one of its equations and is never a center in that column. Dividing by the smallest power with nonzero coefficient and reducing modulo $b$ gives a contradiction.

It remains to enumerate the score orderings, including ties. The pairwise score comparisons within columns form an arrangement of $h=O(n^2(m+1))$ hyperplanes in the $2n$ variables $(\alpha',c)$. There are at most $\sum_{j=0}^{2n}2^j\binom hj$ faces of all dimensions, by induction on the number of hyperplanes, since inserting a hyperplane increases the face count by at most twice the number of faces of the induced arrangement on it. Enumerate the attainable sign patterns incrementally, testing each extension by linear programming with $\sum_i\alpha'_i=1$ and a common positive margin for all strict inequalities, including $\alpha'_i>0$.

For each pattern, enumerate the counts of all but the center in each tied group and recover the center's count from the group total. By the claim, there are at most $(m+1)^{2n}$ choices, since every noncenter is a real agent with cap at most $m$. Check feasibility, EF[1,1], and fPO for the original values, the last by linear programming. The stronger guarantee ensures that some enumerated allocation passes all three tests. The total running time is $(n(m+1))^{O(n)}\operatorname{poly}(\ell)$. Finally, remove dummy copies and lift the category totals as in \cref{sec:padding}.
\end{proof}

\section{Two Agents}\label{sec:two}
Throughout this section, $n=2$. The complete feasible allocations are then the partitions $(S,T)$ of $E$ into two independent sets, and exchanging the two bundles of such a partition gives another one. The same holds for complete feasible $(L,H)$-balanced allocations.

\subsection{Block exchange}
For a partition $(S,T)$ of $E$ into two independent sets, an \emph{exchange sequence} starting at $(S,T)$ is a sequence of such partitions, beginning with $(S,T)$, in which each step moves at most one element of $S$ into the second part and at most one element of $T$ into the first part, and no element moves twice.

\begin{definition}[Block-exchange property]\label{def:block}
A matroid has the \emph{block-exchange property} if, for every partition $(S,T)$ of its ground set into two independent sets, there are exchange sequences starting at $(S,T)$ such that every element moves in exactly one of them, and no partition in these sequences has a part larger than $\max\{|S|,|T|\}$.
\end{definition}

For a partition into two bases $A$ and $B$ of a matroid of rank $r$, every step of an exchange sequence is a swap of one element of $A$ with one element of $B$, since a set of $r+1$ elements is dependent, and the size condition holds automatically. Gabow's conjecture~\citep{Gabow1976Exchange,CordovilMoreira1993} asserts that for any two disjoint bases $A$ and $B$ of a matroid, there are orderings $a_1,\ldots,a_r$ of $A$ and $b_1,\ldots,b_r$ of $B$ such that $(A\setminus\{a_1,\ldots,a_s\})\cup\{b_1,\ldots,b_s\}$ and $(B\setminus\{b_1,\ldots,b_s\})\cup\{a_1,\ldots,a_s\}$ are bases for every $s\le r$. It thus asks for a single exchange sequence that moves every element. \Cref{def:block} allows several sequences, each starting from the original partition, and it also concerns partitions into independent sets that are not bases. We say that a matroid has \emph{block exchange for bases} if the condition of \cref{def:block} holds for every partition of its ground set into two bases.

\begin{lemma}\label{lem:contract}
If $M/C$ has block exchange for bases for every independent set $C$ of a matroid $M$, then $M$ has the block-exchange property.
\end{lemma}
\begin{proof}
Let $(S,T)$ be a partition of $E$ into two independent sets. Extend $S$ to a basis $S\cup P$ with $P\subseteq T$, and $T$ to a basis $T\cup Q$ with $Q\subseteq S$. The set $C=P\cup Q$ is independent, as a subset of $S\cup P$, and $A=S\setminus Q$ and $B=T\setminus P$ are bases of $M/C$ that partition its ground set $E\setminus C$. Take exchange sequences for $(A,B)$ in $M/C$ as in \cref{def:block}, and run each of them starting at $(S,T)$ while keeping $Q$ in the first part and $P$ in the second part. Every resulting part is independent in $M$, since it is contained in the union of a basis of $M/C$ and $C$. Next, pair $\min\{|P|,|Q|\}$ elements of $P$ with elements of $Q$ arbitrarily, and for every pair $(p,q)$, add the one-step sequence from $(S,T)$ to $(S-q+p,T-p+q)$; both parts are independent, since $S-q+p\subseteq S\cup P$ and $T-p+q\subseteq T\cup Q$. For every remaining element of $P$ or $Q$, add the one-step sequence that moves it alone to the other part, which keeps both parts independent for the same reason. Every element moves in exactly one sequence, and each step moves at most one element of each part. The steps of the first two kinds preserve the sizes of the parts. Since $|S|+|P|=|T|+|Q|$, all remaining elements lie in the larger of $S$ and $T$, and moving one of them to the smaller part creates no part larger than $\max\{|S|,|T|\}$.
\end{proof}

Gabow's conjecture for a matroid gives block exchange for bases with a single sequence. A base ordering $\sigma$ gives it with the one-step sequences that swap $a$ and $\sigma(a)$ for $a\in A$. Base-orderable matroids are closed under taking minors~\citep{boninSavitsky2016}, so they have the block-exchange property by \cref{lem:contract}; we know of no proof of Gabow's conjecture for them. Gabow's conjecture holds for strongly base-orderable matroids~\citep{Bonin2013Sparse,BercziJanosikMatravolgyi2026}, graphic matroids~\citep{Wiedemann1984,KajitaniUenoMiyano1988,CordovilMoreira1993}, split matroids, which include all paving matroids~\citep{BercziSchwarcz2024Split}, and regular and max-flow min-cut matroids~\citep{BercziMatravolgyiSchwarcz2026}. Each of these classes is closed under taking minors~\citep{boninSavitsky2016,tutte1965,joswigSchroeter2017,seymour1977}, so all of these matroids have the block-exchange property. Transversal and laminar matroids, and hence partition matroids, are strongly base-orderable~\citep{brualdiScrimger1968,takazawaYokoi2019}. We conjecture that the property holds in general.

\begin{conjecture}\label{conj:block}
Every matroid has the block-exchange property.
\end{conjecture}

By \cref{lem:contract}, \cref{conj:block} is equivalent to the statement that every matroid has block exchange for bases, and Gabow's conjecture implies it. For a single partition into bases, sequences as in \cref{def:block} need not combine into a single sequence. In \cref{app:block}, we give an example of such a partition. Whether some matroid has the block-exchange property but violates Gabow's conjecture is open.

\paragraph{Related work on serial exchange.} \citet{Gabow1976Exchange} asked whether two disjoint bases of a matroid of rank $r$ can trade places through $r$ symmetric exchanges of single elements. \citet{GreeneMagnanti1975} had conjectured a serial symmetric exchange for any prescribed subset of a basis, as did \citet{KotlarZiv2013} independently, and \citet{Wiedemann1984} and \citet{CordovilMoreira1993} stated Gabow's question as a conjecture. \citet{Gabow1976Exchange} also decomposes a prescribed symmetric exchange into successive blocks with serial exchanges within each block, allowing the matching to depend on the side; our block-exchange property instead lets all blocks start from the original pair. For matroids representable over a field of characteristic zero, \citet{OkiSchwarcz2025} show that two complementary bases can trade places through a sequence of symmetric exchanges, in which an element may move more than once, and derive EF1 for two agents when at least one of the two valuations is additive.

\subsection{Pareto optimality}
For an additive valuation $v$ and integers $L\le H$ such that a complete feasible $(L,H)$-balanced allocation exists, the \emph{maximin share} of $v$ is
\[
\mu_{L,H}(v)=\max\bigl\{\min\{v(S),v(T)\}:(S,T)\text{ is a complete feasible $(L,H)$-balanced allocation}\bigr\}.
\]
This is the maximin share of \citet{Budish2011} among feasible partitions.

\thmTwoPo*

For $(L,H)=(0,m)$, \cref{thm:two-po} gives a complete feasible allocation that is EF[1,1] and PO, and for $(L,H)=(\lfloor m/2\rfloor,\lceil m/2\rceil)$, it gives a balanced one that is EF[1,1] and PO among complete feasible balanced allocations. It applies unconditionally to base-orderable, strongly base-orderable, graphic, split, regular, and max-flow min-cut matroids, and to every matroid if \cref{conj:block} or Gabow's conjecture holds. The proof shows moreover that both agents can receive at least their maximin shares, with either agent envy-free. By \cref{prop:fpo-two}, PO cannot be strengthened to fPO, even for transversal matroids and for the graphic matroid of the complete graph on four vertices. The proof relies on the following lemma. \citet{AkramiLiuRajVegh2026} use a related first-crossing argument along a single Gabow sequence to show that, under Gabow's conjecture, leximin partitions into bases are EF1 for identical valuations.

\begin{lemma}\label{lem:mms}
Let $M$ have the block-exchange property, let $(S,T)$ be a complete feasible $(L,H)$-balanced allocation, and let $v$ be an additive valuation with $v(S)\ge\mu_{L,H}(v)$. Then $v(T)-v(S)\le D_v(S,T)$.
\end{lemma}
\begin{proof}
Suppose that $\Delta=v(T)-v(S)>D_v(S,T)$. Take exchange sequences starting at $(S,T)$ as in \cref{def:block}. By the size condition, every partition in these sequences has parts of sizes between $\min\{|S|,|T|\}$ and $\max\{|S|,|T|\}$, so it is a complete feasible $(L,H)$-balanced allocation. Define the gain of a partition $(S',T')$ in a sequence as $v(S')-v(S)$. Since every element moves in exactly one sequence, the gains of the final partitions of the sequences sum to $\Delta>0$, so some sequence ends with positive gain. In this sequence, take the first partition with positive gain $g$. The preceding partition has gain at most zero, and the last step moves at most one element of $T$ into the first part and at most one element of $S$ into the second part, so $g\le D_v(S,T)<\Delta$. The resulting partition has values $v(S)+g$ and $v(T)-g$, both strictly greater than $v(S)$. This contradicts $v(S)\ge\mu_{L,H}(v)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:two-po}]
Let agent $1$ choose a complete feasible $(L,H)$-balanced allocation attaining $\mu_{L,H}(v_1)$, and let agent $2$ choose her preferred bundle in it, which is possible since exchanging the two bundles preserves feasibility and balance. Agent $1$ then receives at least $\mu_{L,H}(v_1)$, and agent $2$ receives at least $v_2(E)/2\ge\mu_{L,H}(v_2)$. Among the complete feasible $(L,H)$-balanced allocations that give both agents at least these utilities, choose one that maximizes $v_1+v_2$; it is PO among complete feasible $(L,H)$-balanced allocations. Agent $1$ satisfies EF[1,1] by \cref{lem:mms}, and agent $2$ is envy-free, since she receives at least half of her value for $E$. Exchanging the roles of the agents makes agent $1$ envy-free instead.
\end{proof}

\subsection{Fractional Pareto optimality under laminar matroids}
\thmTwoFpo*

For $(L,H)=(0,m)$ and for balanced allocations, \cref{thm:two-fpo} gives the corresponding EF[1,1] and fPO allocations. For partition matroids and $(L,H)=(0,m)$, it follows from the algorithm of \citet{ShoshanHazonSegalHalevi2023}, which returns an EF[1,1] allocation that maximizes welfare for strictly positive weights. The theorem does not extend to three agents under partition matroids or to two agents under transversal matroids (\cref{thm:fpo,prop:fpo-two}).

\begin{proof}
Let the laminar matroid be given by a laminar family $\cJ$ with capacities $q_J$. Replace $L$ by $\max\{L,0\}$ and $H$ by $\min\{H,m\}$, which changes nothing. A complete feasible $(L,H)$-balanced allocation exists, so $2H\ge m$. Add a set $Z$ of $2H-m$ zero-valued dummy items, let $E'=E\cup Z$, and consider the laminar family $\cJ'=\cJ\cup\{Z,E'\}$ with capacities $q_Z=H-L$ and $q_{E'}=H$, omitting $Z$ if it is empty. Call $X\subseteq E'$ \emph{admissible} if both $X$ and $E'\setminus X$ are independent in the laminar matroid of $\cJ'$, and let $\mathcal B$ be the family of admissible sets; every admissible set has exactly $H$ elements. The pairs $(X\cap E,E\setminus X)$ for $X\in\mathcal B$ are exactly the complete feasible $(L,H)$-balanced allocations: $X$ has $H-|X\cap Z|\ge L$ real items and $E'\setminus X$ likewise, and conversely an allocation $(S,T)$ extends by giving $H-|S|\le H-L$ dummies to $S$ and the other $H-|T|$ dummies to $T$. Every complete feasible $(L,H)$-balanced fractional allocation extends to the padded instance by giving each agent $i$ dummy mass $H-x_i(E)\in[0,H-L]$, spread evenly over $Z$, and all utilities are preserved. By \cref{lem:poly}, applied to the padded instance with both bounds equal to $H$, the complete feasible fractional allocations of the padded instance with row sums $H$ form the convex hull of the allocations $(X,E'\setminus X)$ with $X\in\mathcal B$. Since dummies have value zero, removing them changes neither utilities nor $D_i$. Hence it suffices to find $X\in\mathcal B$ such that $(X,E'\setminus X)$ is EF[1,1] and maximizes $\lambda v_1(X)+(1-\lambda)v_2(E'\setminus X)$ over $\mathcal B$ for some $\lambda\in(0,1)$, where dummies have value zero.

We first show that $\mathcal B$ is the family of bases of a matroid. This also follows from the generalized-matroid structure that \citet{takazawaYokoi2019} establish for the independent sets of a laminar matroid with independent complements, since all members of $\mathcal B$ have the same size; we give a direct proof. For $J\in\cJ'$, admissibility of $X$ means $|J|-q_J\le|X\cap J|\le q_J$; call $J$ \emph{lower-tight} at $X$ if $|X\cap J|=|J|-q_J$ and \emph{upper-tight} if $|X\cap J|=q_J$. Let $X,Y\in\mathcal B$ and $x\in X\setminus Y$. Since $E'$ is lower-tight at $X$, there is a smallest lower-tight set $J$ containing $x$. Among the upper-tight sets contained in $J$ that avoid $x$, take the maximal ones; they are disjoint, and we let $U$ be their union. Then $|Y\cap U|\le|X\cap U|$ and $|Y\cap J|\ge|X\cap J|$, so, since $x\in(X\setminus Y)\cap(J\setminus U)$, there is $y\in(Y\setminus X)\cap(J\setminus U)$. The lower-tight sets containing $x$ form a chain with smallest member $J$, so each of them contains $y$. An upper-tight set containing $y$ either is contained in $J$, in which case it contains $x$ since $y\notin U$, or contains $J$ by laminarity, in which case it contains $x$ as well. Replacing $x$ by $y$ can only violate the lower bound of a lower-tight set that contains $x$ but not $y$, or the upper bound of an upper-tight set that contains $y$ but not $x$, and neither exists. Hence $X-x+y\in\mathcal B$, which proves the basis exchange property.

Linear functions of $X$ over $\mathcal B$ are maximized over the base polytope of this matroid, whose edges join bases that differ by a single exchange~\citep{GGMS1987}. As $\lambda$ increases from a sufficiently small positive number to a number sufficiently close to one, the maximizers of $\lambda v_1(X)+(1-\lambda)v_2(E'\setminus X)$ change at finitely many values of $\lambda$; at each of them, the maximizers before and after lie in a common optimal face, whose graph is connected. Hence there is a sequence $X^0,\ldots,X^t$ of maximizers for values of $\lambda$ in $(0,1)$ in which consecutive members differ by a single exchange. Each allocation $(X^s,E'\setminus X^s)$ maximizes welfare for strictly positive weights, so it is fPO. For $\lambda$ small enough, $X^0$ maximizes $v_2(E'\setminus X)$ over $\mathcal B$, so agent $2$ is envy-free at $X^0$, since $E'\setminus X^0$ is also admissible. Likewise, agent $1$ is envy-free at $X^t$.

No allocation in the sequence has both agents violating EF[1,1], since a violation implies strict envy and exchanging the two bundles would then be a Pareto improvement. Suppose that no allocation in the sequence is EF[1,1]. Then each of them has exactly one violating agent, which is agent $1$ at $X^0$ and agent $2$ at $X^t$, so some consecutive allocations can be written as $(S+a,T+b)$ and $(S+b,T+a)$, with agent $1$ violating at the first and agent $2$ violating at the second. Since $D_1(S+a,T+b)\ge v_1(b)-v_1(a)$, the violation of agent $1$ implies $v_1(T)>v_1(S)$, and similarly the violation of agent $2$ implies $v_2(S)>v_2(T)$. The allocation $(T+a,S+b)$, obtained from the second one by exchanging the bundles, is feasible and gives agent $1$ utility $v_1(T)+v_1(a)>v_1(S)+v_1(a)$ and agent $2$ utility $v_2(S)+v_2(b)>v_2(T)+v_2(b)$. It Pareto dominates $(S+a,T+b)$, a contradiction.
\end{proof}

\section{Open Questions}\label{sec:open}
\Cref{thm:main} settles whether EF1 and PO are compatible under all matroid constraints. We highlight three questions that remain.

\paragraph{EF1 alone.} Does every matroid constraint that admits a complete feasible allocation also admit a complete feasible EF1 allocation? This question of \citet{Suksompong2021} is open for goods with nonidentical additive valuations~\citep{CooksonShah2026Reductions}. Our instances do not resolve it, since they admit complete feasible EF1 allocations.

\paragraph{Free disposal of goods.} Suppose that goods may remain unallocated and that PO is defined among all feasible allocations, complete or partial. Do EF1 and PO allocations of goods then exist under every matroid constraint? This is known for binary valuations~\citep{BenabbouEtAl2021,BabaioffEzraFeige2021} and, more generally, when every good $g$ has value $0$ or $w_g$ to each agent, for a weight $w_g$ that does not depend on the agent~\citep{MackenzieSuzuki2026}. For chores, the empty allocation is trivially EF1 and PO in this setting.

\paragraph{Partition matroids.} Does every instance of goods under a partition matroid that admits a complete feasible allocation admit one that is EF1 and PO? For chores, only the case of three agents is open, since \cref{sec:partition} gives counterexamples for every $n\ge4$ and \cref{thm:two-fpo} covers two agents.

\FloatBarrier
\bibliography{matroid-ef1-po}

\appendix
\section{EF1 and Fractional Pareto Optimality}\label{app:fpo}
In this appendix, we prove \cref{thm:fpo}, with instances for every $n\ge3$, and show that EF1 and fPO can be incompatible even for two agents under a transversal matroid.

\subsection{Partition matroids}
\thmFpo*
\begin{proof}
We give instances for every $n\ge3$. For three agents, take categories of capacity one. The following rows give the values of goods and the costs of chores for agents $1,2,3$, and parentheses delimit categories:
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 & \text{Goods}&\text{Chores}\\ \hline
1&(11,9)\ (10,7)\ (5)&(2,11)\ (3,10)\ (6,6)\\
2&(10,7)\ (11,9)\ (5)&(3,10)\ (2,11)\ (6,6)\\
3&(9,8)\ (9,8)\ (6)&(1,9)\ (1,9)\ (7,7)
\end{array}
\]
For a fixed allocation $X$, write $p(g)$ for the agent who receives item $g$. The complete feasible fractional allocations form the product, over the categories, of the polytopes of fractional assignments of the items of a category in which every agent receives mass at most one, and each such polytope is the convex hull of its integral points by \cref{lem:poly}. Hence, by \cref{lem:poly}, $X$ is fPO if and only if some $\alpha\in\R^3_{>0}$ satisfies $\alpha\cdot h\ge0$ for every complete feasible assignment $q$ of the items of a single category, where
\[
h_i=\sum_{g\text{ in the category}}v_i(g)\bigl(\mathbf 1_{p(g)=i}-\mathbf 1_{q(g)=i}\bigr).
\]
With the coordinate inequalities $\alpha_i\ge0$, these inequalities define a pointed cone in $\R^3$, which contains a strictly positive vector if and only if the union of the supports of its extreme rays covers all three coordinates, since one may add the covering rays. Every extreme ray is orthogonal to two linearly independent vectors among the vectors $h$ and the unit vectors, so it is a multiple of their cross product. The following Python code enumerates the complete feasible allocations of both instances, counts the EF1 allocations, and tests both orientations of every such cross product using integer arithmetic.
\begingroup\small
\begin{verbatim}
from itertools import combinations, permutations, product

def cross(x, y):
    return tuple(x[(i+1)%3]*y[(i+2)%3] - x[(i+2)%3]*y[(i+1)%3]
                 for i in range(3))

def counts(rows, categories):
    agents = range(3)
    choices = [list(permutations(agents, len(c))) for c in categories]
    total = fair = supported = 0
    for owners in product(*choices):
        total += 1
        bundles = [[g for c, p in zip(categories, owners)
                    for g, j in zip(c, p) if j == i] for i in agents]
        def violation(r, s, t):
            gap = sum(r[g] for g in t) - sum(r[g] for g in s)
            return gap > max([0]+[r[g] for g in t]) + max([0]+[-r[g] for g in s])
        if any(violation(r,s,t) for r,s in zip(rows,bundles) for t in bundles):
            continue
        fair += 1
        H = {(1,0,0), (0,1,0), (0,0,1)}
        for c, p, options in zip(categories, owners, choices):
            for q in options:
                h = tuple(sum(r[g]*((u == i)-(v == i)) for g,u,v in zip(c,p,q))
                          for i,r in enumerate(rows))
                if any(h):
                    H.add(h)
        cover = set()
        for x,y in combinations(H,2):
            w = cross(x,y)
            if max(w) <= 0:
                w = tuple(-a for a in w)
            if min(w) < 0 or not any(w):
                continue
            if all(sum(a*b for a,b in zip(h,w)) >= 0 for h in H):
                cover.update(i for i in agents if w[i] > 0)
        supported += len(cover) == 3
    return total, fair, supported

G = [(11,9,10,7,5),(10,7,11,9,5),(9,8,9,8,6)]
C = [(2,11,3,10,6,6),(3,10,2,11,6,6),(1,9,1,9,7,7)]
assert counts(G, [(0,1),(2,3),(4,)]) == (108,32,0)
assert counts([tuple(-a for a in r) for r in C],
              [(0,1),(2,3),(4,5)]) == (216,64,0)
\end{verbatim}
\endgroup
The assertions hold, giving the following counts. In both instances, no EF1 allocation is fPO.
\[
\begin{array}{lrrr}\toprule
 &\text{Complete feasible} & \text{EF1} & \text{EF1 and fPO}\\\midrule
\text{Goods} &108&32&0\\
\text{Chores}&216&64&0\\\bottomrule
\end{array}
\]

For $n\ge4$, we give a separate construction using just \emph{two} categories of capacity one. In particular, the bound of one deletion per category cannot in general be reduced to $r-1$ deletions in total for $r$ categories, as it already fails for $r=2$.

First let $n=4$. For goods, the values in the two categories $A$ and $B$ are
\[
\begin{array}{c@{\quad}rrrr@{\qquad}rrrr}
\toprule
 &\multicolumn{4}{c}{A}&\multicolumn{4}{c}{B}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
 &a_1&a_2&a_3&a_4&b_1&b_2&b_3&b_4\\ \midrule
1&6&1&5&2&6&1&5&2\\
2&5&2&6&1&6&2&5&1\\
3&6&2&5&1&5&2&6&1\\
4&5&1&6&2&5&1&6&2\\ \bottomrule
\end{array}
\]
Call the odd-indexed items \emph{high} and the even-indexed items \emph{low}. Each agent receives one item per category. In an EF1 allocation each agent must receive one high and one low item. Otherwise, someone receives two low items worth at most $4$ in total and envies a holder of two high items even after either deletion, since each high item is worth at least $5$.

Give each agent half of every item she values at $6$ or $2$. This fractional allocation is complete and feasible, since each item has two such agents and each agent has two such items per category. It gives everyone utility $8$, the most any agent can obtain from one high and one low item. Hence an EF1 and fPO allocation would have to give every agent utility $8$, using only assignments of items to agents who value them at $6$ or $2$.

In each category these assignments form an eight-cycle in the bipartite graph of agents and items. The cycle has exactly two perfect matchings. In $A$ the possible sets of high-item recipients are $\{1,2\}$ and $\{3,4\}$, and in $B$ they are $\{1,3\}$ and $\{2,4\}$. Each set in the first list intersects each set in the second in exactly one agent. Thus someone receives two high items, a contradiction.

For chores, give agent $i$ cost $7-v_i(g)$ for item $g$. Every complete feasible bundle, even fractionally, has size two, so each agent's utility decreases by exactly $14$ and all Pareto comparisons are unchanged. EF1 still requires one item of each kind. A holder of two low items retains cost at least $5$ after either deletion, while two high items together cost at most $4$.

For $n>4$, add $n-4$ agents and $n-4$ fillers in each category. For goods, the original agents value fillers at zero and the new agents value fillers at one and original items at zero. For chores, the original agents have cost $8$ for fillers and the new agents have cost zero for fillers and one for original items. If a new agent receives an original item, some original agent receives a filler in the same category, and exchanging the two strictly benefits both. Thus any fPO allocation assigns all original items to the original agents. Its restriction to them is fPO, since any fractional Pareto improvement extends by leaving the fillers fixed. If the allocation were also EF1, so would be its restriction, contradicting the four-agent case.
\end{proof}

\subsection{Two agents}
\begin{proposition}\label{prop:fpo-two}
There exist instances with two agents, with additive goods and with additive chores, under a transversal matroid that admit a complete feasible allocation but no complete feasible allocation that is EF1 and fPO.
\end{proposition}
The same instances also work under the graphic matroid of the complete graph on four vertices, which is paving.
\begin{proof}
Consider six items $1,\ldots,6$, identified in this order with the edges $12,13,23,01,02,03$ of the complete graph on the vertices $0,1,2,3$. In the transversal matroid, there are three slots $1,2,3$, and each edge may use either of its nonzero endpoints as a slot. This is the transversal matroid of Example~4.1 of \citet{takazawaYokoi2019}. We also consider the graphic matroid of this graph. Both matroids have rank three, so in a complete feasible allocation each agent receives exactly three items. Writing sets as strings of digits, a set of three items is dependent in the transversal matroid exactly when it is $145$, $246$, or $356$, and it is dependent in the graphic matroid exactly when it is one of these sets or $123$. The goods valuations are
\[
v_1=(3,6,1,2,6,1),\qquad v_2=(1,6,1,1,5,2).
\]
A complete feasible allocation is determined by the bundle $S$ of agent $1$, and both $S$ and its complement must be independent. In the transversal matroid, the possible bundles $S$ containing item $1$ are $123$, $125$, $126$, $134$, $136$, $146$, and $156$; together with their complements, these are all $14$ possible bundles. The graphic matroid excludes $123$ and its complement $456$.

For a possible bundle $S$, let $(u,w)=(v_1(S),v_2(E\setminus S))$. Since $v_2(E)=16$ and $v_1-v_2=(2,0,0,1,1,-1)$, we have $u+w=16+(v_1-v_2)(S)$. A set of three items has $(v_1-v_2)(S)\ge3$ only if it contains item $1$ and item $4$ or $5$, that is, only for $145$, $124$, $134$, $125$, and $135$. Among these, only $134$ and $125$ are possible bundles. Hence $u+w\le19$, with equality only for $S=134$ and $S=125$, which give $(u,w)=(6,13)$ and $(u,w)=(15,4)$; both bundles and their complements are spanning trees, so both allocations are also feasible in the graphic matroid. Moreover, $u\le15$ and $w\le13$ for every possible bundle, since these are the largest values of a set of three items under $v_1$ and $v_2$. By \cref{lem:poly}, every point $(u',19-u')$ with $6\le u'\le15$ is the utility vector of a complete feasible fractional allocation. Every other possible bundle has $u+w\le18$ and is Pareto dominated by such a point: take $u'=\max\{u,6\}$, so that $u'\ge u$ and $19-u'\ge w$, with at least one inequality strict. Neither of the two remaining allocations is EF1. For $S=134$, agent $1$ has utility $6$ and values $E\setminus S=256$ at $13$, which is $7$ after deleting her most valuable item there. For $S=125$, agent $2$ has utility $4$ and values $S$ at $12$, which is $6$ after deleting her most valuable item there. Thus no complete feasible allocation is EF1 and fPO, in either matroid.

For chores, use the same numbers as costs, $c_1=v_1$ and $c_2=v_2$. Exchanging the two rows maps the complete feasible fractional allocations onto themselves, since both agents face the same matroid. Under this map, the cost of agent $i$ for $x_i$ equals $c_i(E)$ minus her utility for her new row in the goods instance, so Pareto dominance among complete feasible fractional allocations in the chores instance corresponds to Pareto dominance in the goods instance. Moreover, for an allocation $(X_1,X_2)$, the chores condition $c_i(X_i)-\max_{g\in X_i}c_i(g)\le c_i(X_{3-i})$ is the goods condition for EF1 of agent $i$ in the exchanged allocation, with the deleted chore becoming the deleted good. Hence the chores instance has no complete feasible allocation that is EF1 and fPO either.
\end{proof}

\section{Block Exchange without a Single Sequence}\label{app:block}
We give a partition into two bases for which exchange sequences as in \cref{def:block} cannot be combined into a single exchange sequence. Over $\R$, let $A$ consist of the columns $a_1,\ldots,a_4$ of the identity matrix of order four, and $B$ of the columns $b_1,\ldots,b_4$ of $2I-J$, where $J$ is the all-ones matrix of order four. Exchanging $a_i$ with $b_i$ for all $i$ in a set $K$ preserves both bases exactly when the principal submatrices of $2I-J$ on $K$ and on its complement are nonsingular, and a principal submatrix of order $s\ge1$ has determinant $2^{s-1}(2-s)$. Hence every swap of $a_i$ with $b_i$ is feasible on its own, while no two of them can be performed together. These four one-step sequences satisfy the condition of \cref{def:block} for the partition $(A,B)$ of the eight columns, but cannot be concatenated. This pair still admits a single sequence with a different matching, which exchanges $a_1,a_2,a_3,a_4$ against $b_1,b_3,b_2,b_4$ in this order.

\end{document}